\documentclass[11pt]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[letterpaper,margin=1.13in,headheight=14pt]{geometry}
\usepackage{lmodern,xcolor}
\usepackage[expansion=false]{microtype}
\definecolor{ink}{HTML}{154B62}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Johnny Paglino},pdftitle={Nilpotent Lie algebras with the fewest derivations begin in dimension 14},pdfsubject={Nilpotent Lie algebras and their derivations}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\g}{\mathfrak g}
\newcommand{\m}{\mathfrak m}
\DeclareMathOperator{\Der}{Der}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\wt}{wt}
\newcommand{\br}[3]{$[#1,#2]$&$#3$\\}

\title[Nilpotent Lie algebras with the fewest derivations]{Nilpotent Lie algebras with the fewest derivations begin in dimension 14}
\author{Johnny Paglino}
\urladdr{https://github.com/paglijoh-code}
\date{1 January 2027}
\begin{document}
\begin{abstract}
A nilpotent Lie algebra of dimension $n\ge2$ over any field has
at least $n+1$ linearly independent derivations. In characteristic zero
this follows from a stronger inequality of Carles. Derivations are infinitesimal symmetries, so algebras that attain the bound are
the nilpotent Lie algebras with the least symmetry their dimension allows. We show that over $\C$ the smallest dimension
in which the bound is attained is $14$, and we find all algebras of dimension $14$ that attain it.
They form one polynomial family with five parameters, of weights $2,2,3,4,5$. Every nonzero parameter vector gives an
algebra with exactly $15$ independent derivations, and two of these algebras are isomorphic exactly when their
parameter vectors differ by the weighted scaling. In particular there are
infinitely many isomorphism classes, over $\Q$ and over $\C$. The proof that there are no others is
a case analysis. It uses the ranks of explicit matrices, computed exactly by short programs.
\end{abstract}
\maketitle

\section{Introduction}

How few derivations can a nilpotent Lie algebra have? The inner derivations
of $\g$ form a space of dimension $\dim\g-\dim Z(\g)$, where $Z(\g)$ is the center,
and there are always others. All Lie algebras here are finite dimensional, and
$\Der\g$ is the space of derivations of $\g$.

\begin{theorem}\label{thm:bound}
Let $\g$ be a nilpotent Lie algebra of dimension $n\ge2$ over an arbitrary field.
Then $\dim\Der\g\ge n+1$.
\end{theorem}

The hypothesis $n\ge2$ is needed, since a one-dimensional algebra has only a
one-dimensional space of derivations. An abelian algebra of dimension
$n$ has $n^2$. Over the complex numbers the bound is first attained in dimension $14$.

\begin{theorem}\label{thm:least}
Let $\g$ be a complex nilpotent Lie algebra of dimension $n\ge2$ with $\dim\Der\g=n+1$. Then $n\ge14$. If $n=14$, then
$\g$ is isomorphic to an algebra $\mu_p$ with $p\ne0$ of the family in Theorem~\ref{thm:family} below.
\end{theorem}

The first statement holds over every field $k$ of characteristic zero. Indeed, $\g$ is defined over a finitely generated subfield, which
embeds in $\C$, and $\dim\Der\g$ does not change under field extensions. We state the second one over $\C$ only.

Here is an example.

\begin{theorem}\label{thm:example}
Let $k$ be a field of characteristic zero. Let $\g$ have the basis
$e_1,\dots,e_7$, $f_7,\dots,f_{11}$, $f_{13}$, $f_{14}$ and the brackets
\begin{gather*}
 [e_i,e_j]=(j-i)e_{i+j}+\omega_{ij}\quad(i<j),\qquad
 [e_i,f_j]=(i+j-12)f_{i+j},\qquad [f_i,f_j]=0,
\end{gather*}
where $e_m=0$ for $m>7$ and $f_m=0$ for $m>14$. There is no vector $f_{12}$, and its coefficient would be zero. The nonzero $\omega_{ij}$ are
\begin{align*}
 \omega_{23}&=-f_9, &
 \omega_{24}&=f_{10}, &
 \omega_{25}&=-f_7-f_{11}, &
 \omega_{34}&=3f_7+2f_{11},\\
 \omega_{26}&=2f_8, &
 \omega_{35}&=-4f_8, &
 \omega_{27}&=-f_9, &
 \omega_{36}&=-f_9,\\
 \omega_{45}&=8f_9, &
 \omega_{37}&=2f_{10}, &
 \omega_{46}&=-4f_{10}, &
 \omega_{47}&=-f_{11},\\
 \omega_{56}&=3f_{11}.
\end{align*}
Then $\g$ is a nilpotent Lie algebra of dimension $14$ and $\dim\Der\g=15$.
\end{theorem}

Here the $e_i$ span, modulo the $f_j$, a quotient of the Lie algebra with basis
$e_1,e_2,\dots$ and brackets $[e_i,e_j]=(j-i)e_{i+j}$,
and the $f_j$ span an abelian ideal. If the index is taken as a weight,
every bracket preserves weights except for four terms:
$-f_9$ in $\omega_{23}$, $f_{10}$ in $\omega_{24}$, $-f_{11}$ in $\omega_{25}$ and
$2f_{11}$ in $\omega_{34}$. They raise the weight by $4$.
Without them the algebra has one more derivation, which multiplies each basis
vector by its weight. So the four terms destroy this derivation and create no other.

They can be inserted with a coefficient, and there are four further
directions in which the graded algebra can be changed. Give the parameters
$p=(p_2,q_2,p_3,p_4,p_5)\in k^5$ the weights $2,2,3,4,5$ and put
\[
 \lambda\cdot p=(\lambda^2p_2,\lambda^2q_2,\lambda^3p_3,\lambda^4p_4,\lambda^5p_5)
 \qquad(\lambda\in k^*).
\]
Table~\ref{tab} defines a bracket $\mu_p$ on the space above,
with coefficients that are polynomials in $p$ over $\mathbb Z$. The algebra of
Theorem~\ref{thm:example} is $\mu_{(0,0,0,1,0)}$.

\begin{theorem}\label{thm:family}
Let $k$ be a field of characteristic zero.
\begin{enumerate}
\item For every $p\in k^5$ the bracket $\mu_p$ is a nilpotent Lie algebra
 with one-dimensional center.
\item $\dim\Der\mu_p=15$ if $p\ne0$, and $\dim\Der\mu_0=16$.
\item For $p\ne0$ every derivation of $\mu_p$ is nilpotent.
\item $\mu_p$ and $\mu_{p'}$ are isomorphic over $k$ if and only if $p'=\lambda\cdot p$
 for some $\lambda\in k^*$.
\end{enumerate}
\end{theorem}

Thus, over an algebraically closed field, the isomorphism classes of members with $p\neq0$ are the points
of the weighted projective space $\mathbb P(2,2,3,4,5)$. By Theorem~\ref{thm:least}, for $k=\C$ these are all nilpotent Lie algebras of dimension $14$
with $15$ independent derivations.

\begin{corollary}\label{cor:inf}
For $t\in k$ let $\g_t=\mu_{(0,0,t,1,0)}$. Then $\g_s\cong\g_t$ if and only if $s^4=t^4$. In
particular the algebras $\g_1,\g_2,\g_3,\dots$ have $15$ independent derivations each and are
pairwise nonisomorphic, even over $\C$.
\end{corollary}
\begin{proof}
If $\lambda\cdot(0,0,s,1,0)=(0,0,t,1,0)$, then $\lambda^4=1$ and $t=\lambda^3s$, so $t^4=s^4$.
Conversely let $t^4=s^4\neq0$ and put $\zeta=t/s$. Then $\lambda=\zeta^{-1}$ satisfies
$\lambda^4=1$ and $\lambda^3=\zeta$.
\end{proof}

The dimension of $H^1(\g,\g)$ is $\dim\Der\g-n+\dim Z(\g)$. For $n\ge2$ it is at least $2$, by a theorem of Dixmier that we quote below. So we also get the following.

\begin{corollary}\label{cor:H1}
Let $\g$ be a complex nilpotent Lie algebra of dimension $n\ge2$ with $\dim H^1(\g,\g)=2$. Then $n\ge14$, and if $n=14$, then $\g\cong\mu_p$ for some $p\ne0$.
\end{corollary}
\begin{proof}
We have $n+1\le\dim\Der\g=n-\dim Z(\g)+2\le n+1$. So Theorem~\ref{thm:least} applies.
\end{proof}

\subsection*{Plan of the paper}
Sections~\ref{sec:bound}--\ref{sec:iso} contain the lower bound, the family and its isomorphism classes. They do not depend on the rest. Sections~\ref{sec:red}--\ref{sec:complete} prove Theorem~\ref{thm:least}.
Let $\dim\Der\g=n+1$, $K=[\g,\g]$, $M=[K,K]$ and $Z=Z(K)$. Section~\ref{sec:red} shows for all $n$ that $\g$ has two generators, $K$ has class at least three, $Z\subseteq M$ and $\dim Z\ge2$.
Sections~\ref{sec:derived} and~\ref{sec:center} show for $n\le14$ that $M$ is abelian and $\dim Z=2$. Then the two generators act on $K/M$ and on $Z$, and there are three cases according to their first-order action. In the first case
they act on $K/M$ in two independent directions (Section~\ref{sec:twodir}). In the other two cases some generator acts as zero to first order on $K/M$, and it acts on $Z$ either not as zero (Section~\ref{sec:transverse}) or as zero (Section~\ref{sec:aligned}).
Only the last case is possible, and only for $n=14$. It leaves two graded algebras. One has too many derivations. The other is $\mu_0$, and its filtered deformations are the algebras $\mu_p$ (Section~\ref{sec:complete}). The computations are described in Section~\ref{sec:comp}.

\subsection*{Relation to earlier work}
Theorem~\ref{thm:bound} is not new in characteristic zero. Carles
\cite[Corollaire 2.24]{carles} proves that over an algebraically closed field of
characteristic zero
\[
 \dim\Der\g\ \ge\ n+1+\dim(\Aut(\g)\cdot\mathfrak a)
\]
for every ideal $\mathfrak a$ of codimension one in a nilpotent Lie algebra $\g$ of dimension $n>1$.
The last term is the dimension of the orbit of $\mathfrak a$. Since $\dim\Der\g$ does not change
under field extensions, this gives the bound over every field of characteristic zero. Dixmier
\cite[Th\'eor\`eme 2]{dixmier} proves, over any field, that $\dim H^1(\g,\g)\ge2$
for nilpotent $\g$ of dimension at least two, that is, $\dim\Der\g\ge n-\dim Z(\g)+2$. This gives the
bound when the center has dimension one. We include a short proof of
Theorem~\ref{thm:bound}, because it is elementary, works over every field and shows
what equality means.

T\^og\^o \cite{togo67} proved that a Lie algebra $L\ne[L,L]$ with nonzero center has an outer derivation.
In his paper \cite{togo65} on Lie algebras with ``few derivations'', these words
mean something else, namely that every derivation is the sum of a
derivation in the algebraic hull of the inner ones and a derivation with values in the center.
For filiform Lie algebras of dimension $n\ge10$, Fern\'andez Ouaridi and Omirov
\cite[Lemma 3.2 and Proposition 3.3]{FO} show that $\dim\Der\g\ge n+2$, and that this is attained.
Barrionuevo, Sulca and Tirao \cite[Corollary 5.4]{BST} show that a nilpotent Lie algebra of dimension $n\ge2$
with $\dim H^1(\g,\g)=2$ is not a proper degeneration of another nilpotent Lie algebra. By Theorem~\ref{thm:family} the algebras $\mu_p$ with $p\ne0$
are of this kind, since $15-(14-1)=2$.

The papers of Dixmier and Lister \cite{DL}, Leger and T\^og\^o \cite{LT},
Sat\^o \cite{sato} and Luks \cite{luks,luks77} were not available to us, and we know them only through later ones.
The algebra of Dixmier and Lister has dimension $8$ and $12$ independent derivations, and that of \cite{luks} has dimension $16$ \cite{AC}.
Sat\^o's example, a Lie algebra of dimension $41$ with only inner derivations \cite{GJ}, is not nilpotent. According to \cite{AC}, characteristically
nilpotent algebras of dimensions $10$ to $13$ were found by computer in \cite{luks77}. We do not know whether their derivations were counted there.
The fewest derivations we found in the literature, compared with the dimension, are $n+2$: for $n=10$ in \cite[Proposition~4.4]{BV}, and for filiform algebras in~\cite{FO}.

\section{The lower bound}\label{sec:bound}

\begin{proposition}\label{prop:count}
Let $\g$ be a nilpotent Lie algebra of dimension $n\ge2$ over a field. There is an ideal $I\supseteq[\g,\g]$
of codimension two. Let $x,y\in\g$ span a complement of $I$, and let
$B=\{b\in\g:[b,I]=0\}$ be its centralizer. Then
\begin{equation}\label{eq:count}
 \dim\Der\g=n+\dim\frac{B}{[x,B]+[y,B]}
 +\dim\frac{\{D|_I:D\in\Der\g\}}{\{\ad(z)|_I:z\in\g\}},
\end{equation}
and the second term on the right is at least $1$.
\end{proposition}
\begin{proof}
If $[\g,\g]$ had codimension at most one, then $\g=kx+[\g,\g]$ for some $x$, hence
$[\g,\g]=[\g,[\g,\g]]$. By nilpotence $[\g,\g]=0$ and $n\le1$. So there is a
subspace $I\supseteq[\g,\g]$ of codimension two, and it is an ideal. Its centralizer
$B$ is then an ideal too.

Consider the restriction map $\Der\g\to\Hom(I,\g)$. Its image contains the maps $\ad(z)|_I$, which form
a space of dimension $n-\dim B$. Its kernel consists of the derivations $D$ with $D(I)=0$.
Put $u=D(x)$ and $v=D(y)$. For $i\in I$ we have $[x,i]\in I$, so $0=D[x,i]=[u,i]$, and likewise $[v,i]=0$.
Hence $u,v\in B$. Since $[x,y]\in I$, also
\begin{equation}\label{eq:uv}
 0=D[x,y]=[u,y]+[x,v].
\end{equation}
Conversely, if $u,v\in B$ satisfy \eqref{eq:uv}, then the linear map $D$ with $D(I)=0$, $D(x)=u$ and $D(y)=v$
is a derivation, as one checks on the pairs $(x,y)$, $(x,i)$, $(y,i)$ and $(i,i')$.
So the kernel is isomorphic to the kernel of
\[
 B\oplus B\to B,\qquad (u,v)\mapsto[x,v]-[y,u],
\]
whose dimension is $2\dim B-\dim([x,B]+[y,B])$. Adding the dimensions of image and
kernel gives \eqref{eq:count}.

Finally $B\supseteq Z(\g)\ne0$. If $B=[x,B]+[y,B]$, then $B\subseteq[\g,B]$, and by iteration
$B$ lies in every term of the lower central series. This contradicts nilpotence.
\end{proof}

Theorem~\ref{thm:bound} follows. Equality holds if and only if $[x,B]+[y,B]$ has codimension one in $B$
and every derivation of $\g$ agrees on $I$ with an inner one.

\section{The family}\label{sec:family}

Let $V$ be the space with basis $e_1,\dots,e_7$, $f_7,\dots,f_{11}$, $f_{13}$, $f_{14}$ over a field $k$ of
characteristic zero. Give $e_i$ and $f_i$ the weight $i$. So weight $7$ occurs twice,
weight $12$ does not occur, and the other weights from $1$ to $14$ occur once. Let $V_s$ be the
span of the basis vectors of weight $s$, and let
\[
 F_s=\bigoplus_{i\ge s}V_i .
\]
The bracket $\mu_p$ is the alternating bilinear map on $V$ given by Table~\ref{tab},
where brackets of basis vectors that are not listed, in either order, are zero.

\begin{table}[!tp]
\footnotesize
\renewcommand{\arraystretch}{1.06}
\begin{tabular}{@{}l@{\quad$=$\quad}l@{}}
\toprule
\br{e_{1}}{e_{2}}{e_{3}}
\br{e_{1}}{e_{3}}{2 e_{4}}
\br{e_{1}}{e_{4}}{3 e_{5}}
\br{e_{1}}{e_{5}}{4 e_{6}}
\br{e_{1}}{e_{6}}{5 e_{7}}
\br{e_{1}}{e_{7}}{-84q_2 f_{10}+(21p_5+2340q_2p_3)f_{13}}
\br{e_{1}}{f_{7}}{-4 f_{8}}
\br{e_{1}}{f_{8}}{-3 f_{9}}
\br{e_{1}}{f_{9}}{-2 f_{10}}
\br{e_{1}}{f_{10}}{-f_{11}-60q_2 f_{13}}
\br{e_{1}}{f_{13}}{2 f_{14}}
\br{e_{2}}{e_{3}}{e_{5}+(16p_2-11q_2)f_{7}-14p_3 f_{8}-p_4 f_{9}}
\br{e_{2}}{e_{4}}{2 e_{6}+(-32p_2+22q_2)f_{8}+21p_3 f_{9}+p_4 f_{10}}
\br{e_{2}}{e_{5}}{3 e_{7}-f_{7}+(30p_2-15q_2)f_{9}+21p_3 f_{10}-p_4 f_{11}}
\br{e_{2}}{e_{6}}{2 f_{8}+(-14p_2-52q_2)f_{10}-14p_3 f_{11}+(14p_5+720q_2p_3)f_{13}+10q_2p_4 f_{14}}
\br{e_{2}}{e_{7}}{-f_{9}+(6p_2+13q_2)f_{11}+(192p_2q_2-242q_2^2)f_{13}+5p_5 f_{14}}
\br{e_{2}}{f_{7}}{-3 f_{9}+(-6p_2-42q_2)f_{11}+(-132p_2^2-6p_2q_2+5348q_2^2)f_{13}+(-294p_2p_3+2486q_2p_3)f_{14}}
\br{e_{2}}{f_{8}}{-2 f_{10}+(66p_2^2+3p_2q_2-2674q_2^2)f_{14}}
\br{e_{2}}{f_{9}}{-f_{11}+(2p_2-46q_2)f_{13}}
\br{e_{2}}{f_{10}}{(-6p_2+46q_2)f_{14}}
\br{e_{2}}{f_{11}}{f_{13}}
\br{e_{3}}{e_{4}}{e_{7}+3 f_{7}+(6p_2-21q_2)f_{9}-105p_3 f_{10}+2p_4 f_{11}-60q_2p_4 f_{13}}
\br{e_{3}}{e_{5}}{-4 f_{8}+(-4p_2-14q_2)f_{10}+35p_3 f_{11}+(7p_5+2880q_2p_3)f_{13}-40q_2p_4 f_{14}}
\br{e_{3}}{e_{6}}{-f_{9}+(-16p_2-13q_2)f_{11}+(-120p_2q_2+4330q_2^2)f_{13}+(3p_5+1440q_2p_3)f_{14}}
\br{e_{3}}{e_{7}}{2 f_{10}+(-120p_2q_2+3380q_2^2)f_{14}}
\br{e_{3}}{f_{7}}{-2 f_{10}}
\br{e_{3}}{f_{8}}{-f_{11}+(6p_2-18q_2)f_{13}}
\br{e_{3}}{f_{9}}{-8p_2 f_{14}}
\br{e_{3}}{f_{10}}{f_{13}}
\br{e_{3}}{f_{11}}{2 f_{14}}
\br{e_{4}}{e_{5}}{8 f_{9}+(34p_2+33q_2)f_{11}+(360p_2q_2-8240q_2^2)f_{13}+p_5 f_{14}}
\br{e_{4}}{e_{6}}{-4 f_{10}+(180p_2q_2-4120q_2^2)f_{14}}
\br{e_{4}}{e_{7}}{-f_{11}-18q_2 f_{13}}
\br{e_{4}}{f_{7}}{-f_{11}+(12p_2+24q_2)f_{13}}
\br{e_{4}}{f_{8}}{(-6p_2-18q_2)f_{14}}
\br{e_{4}}{f_{9}}{f_{13}}
\br{e_{4}}{f_{10}}{2 f_{14}}
\br{e_{5}}{e_{6}}{3 f_{11}+110q_2 f_{13}}
\br{e_{5}}{e_{7}}{44q_2 f_{14}}
\br{e_{5}}{f_{7}}{-8q_2 f_{14}}
\br{e_{5}}{f_{8}}{f_{13}}
\br{e_{5}}{f_{9}}{2 f_{14}}
\br{e_{6}}{f_{7}}{f_{13}}
\br{e_{6}}{f_{8}}{2 f_{14}}
\br{e_{7}}{f_{7}}{2 f_{14}}%
\bottomrule
\end{tabular}
\medskip
\caption{The bracket $\mu_p$. The parameters $p_2,q_2,p_3,p_4,p_5$ have weights $2,2,3,4,5$.}
\label{tab}
\end{table}

\begin{proposition}\label{prop:jacobi}
For every $p$ the bracket $\mu_p$ is a nilpotent Lie bracket. In $[v_i,v_j]$, for basis vectors $v_i,v_j$,
the coefficient of a basis vector $v_m$ is a
homogeneous polynomial in $p$ of weight $\wt v_m-\wt v_i-\wt v_j\geq0$.
\end{proposition}
\begin{proof}
Homogeneity can be read off from the table. The Jacobi identity for the
$\binom{14}3$ triples of basis vectors is a list of identities between polynomials in
$\mathbb Z[p_2,q_2,p_3,p_4,p_5]$, which hold by direct expansion, see (b) in
Section~\ref{sec:comp}. As the weights of parameters are positive, $\mu_p(F_i,F_j)\subseteq F_{i+j}$.
Since $F_{15}=0$, the algebra is nilpotent.
\end{proof}

We write $\mu_p=\sum_{r\ge0}\mu_p^{(r)}$, where $\mu_p^{(r)}$ maps $V_i\times V_j$ to $V_{i+j+r}$.
Put $B=\mu_0=\mu_p^{(0)}$. The coefficients of $\mu_p^{(r)}$ are homogeneous of
weight $r$ in $p$. Hence $\mu_p^{(1)}=0$, and for $r\ge2$
\begin{equation}\label{eq:linear}
 \mu_p^{(r)}=L_r(p)+(\text{terms with products of parameters of weight less than }r),
\end{equation}
where $L_r(p)$ is linear in the parameters of weight exactly $r$ and $L_r=0$ for $r>5$. For instance,
$L_4(p)=p_4L$, where $L$ sends $(e_2,e_3)$, $(e_2,e_4)$, $(e_2,e_5)$, $(e_3,e_4)$ to
$-f_9$, $f_{10}$, $-f_{11}$, $2f_{11}$.

For $\lambda\in k^*$ let $S_\lambda$ be the map that multiplies $V_i$ by $\lambda^i$. The homogeneity
of the coefficients says that
\begin{equation}\label{eq:scale}
 S_\lambda\colon\mu_p\to\mu_{\lambda\cdot p}\quad\text{is an isomorphism.}
\end{equation}

For an alternating bracket $\mu$ on $V$ and a linear map $D\colon V\to V$ put
\[
 (\delta_\mu D)(u,v)=D\mu(u,v)-\mu(Du,v)-\mu(u,Dv).
\]
So $D$ is a derivation of $\mu$ if and only if $\delta_\mu D=0$. A linear map $D$ of $V$ is a sum
of components $D_r$ of degree $r$, with $D_r(V_i)\subseteq V_{i+r}$. Since $B$ preserves weights,
$\delta_B$ preserves degrees, and $\Der B$ is spanned by homogeneous elements.
The derivation $E$ of $B$ acts on $V_i$ as multiplication by $i$.
Let $U$ and $T$ be the linear maps with
\[
 U(e_1)=f_{13},\qquad T(e_2)=f_{14},
\]
and zero on all other basis vectors.

\begin{lemma}\label{lem:B}
\begin{enumerate}
\item $\dim\Der B=16$. A basis consists of $E$ and the fifteen maps $\ad_B(v)$, for
 the basis vectors $v\ne f_{14}$, $U$ and $T$. These fifteen have positive degree.
\item For $2\le r\le5$, if $p$ satisfies $L_r(p)=\delta_B h$ for some $h$ of degree $r$, then
 the parameters of weight $r$ in $p$ are zero.
\end{enumerate}
\end{lemma}
\begin{proof}
These are statements about ranks of explicit matrices with integer entries,
checked in (c) and (d) of Section~\ref{sec:comp}. Ranks do not change
when $\Q$ is replaced by $k$.
\end{proof}

\begin{lemma}\label{lem:lift}
For every $p$ and every basis vector $v$ of $V$, the maps $\ad_{\mu_p}(v)$, $U$ and $T$ are derivations of $\mu_p$.
Every nonzero $h\in\Der B$ of degree $j>0$ is the lowest-degree component of a derivation of $\mu_p$.
\end{lemma}
\begin{proof}
By the table, $[V,V]$ has no component along $e_1$ or $e_2$, so $U$ and $T$ vanish on $[V,V]$. The vector $f_{14}$ is central, so $T$ is a derivation.
The only nonzero bracket of $f_{13}$ with a basis vector is that with $e_1$. Thus $[Ue_1,v]+[e_1,Uv]=[f_{13},v]=0$ for every basis vector
$v\neq e_1$, and $U$ is a derivation. For a basis vector $v$ of weight $i$, the component of $\ad_{\mu_p}(v)$
in degree $i$ is $\ad_B(v)$, and there are no components of lower degree. By Lemma~\ref{lem:B}(1), $h$
is a linear combination of those maps $\ad_B(v)$, $U$, $T$ that have degree $j$.
Take the same combination for $\mu_p$.
\end{proof}

\section{Counting the derivations}

\begin{proof}[Proof of Theorem~\ref{thm:family}\textup{(1)--(3)}]
\emph{The center.} The fourteenth basis vector $f_{14}$ is central. If $z\ne0$ is central in $\mu_p$, its component
of lowest weight is central in $B$. By Lemma~\ref{lem:B}(1) the maps $\ad_B(v)$ with $v\ne f_{14}$
are linearly independent, so the center of $B$ is $kf_{14}$. Thus $z\in F_{14}=kf_{14}$. With
Proposition~\ref{prop:jacobi} this proves (1).

\emph{Derivations have positive degree.} Let $p\ne0$ and let $D\ne0$ be a derivation of $\mu_p$.
The component of lowest degree in the equation $\delta_{\mu_p}D=0$ says that the lowest
nonzero component of $D$ is a derivation of $B$. By Lemma~\ref{lem:B}(1) it has degree at least
zero, and $D_0=cE$ for some $c\in k$. We claim that $c=0$.

Let $m$ be the least weight of a nonzero parameter in $p$. Then $\mu_p^{(r)}=0$ for $0<r<m$, and
$\mu_p^{(m)}=L_m(p)$ by \eqref{eq:linear}. So the component of $\delta_{\mu_p}D=0$ in degree $m$ is
\[
 \delta_BD_m+\delta_{L_m(p)}(cE)=0 .
\]
On $V_i\times V_j$ the map $\delta_{L_m(p)}(E)$ is $(i+j+m)L_m(p)-iL_m(p)-jL_m(p)=mL_m(p)$. Hence $cm\,L_m(p)=-\delta_BD_m$.
If $c\ne0$, then Lemma~\ref{lem:B}(2) says that the parameters of weight $m$ in $p$ are zero.
This contradicts the choice of $m$. Therefore $c=0$.

\emph{The count.} So every nonzero derivation of $\mu_p$ has a lowest-degree component that is a derivation of $B$ of
positive degree. This proves (3), since a map that raises weights is nilpotent. Filter $\Der\mu_p$ by lowest degree.
Taking lowest-degree components embeds the associated graded space in the positive
part of $\Der B$, which has dimension $15$. By Lemma~\ref{lem:lift} this embedding is onto, so
$\dim\Der\mu_p=15$. For $p=0$ the dimension is $16$ by Lemma~\ref{lem:B}(1).
\end{proof}

This also proves Theorem~\ref{thm:example}. That case can be checked without the
argument above, by computing the rank of one matrix, see (e) in Section~\ref{sec:comp}.

\begin{remark}
For $p\ne0$ a basis of $\Der\mu_p$ is given by the thirteen maps $\ad_{\mu_p}(v)$ with $v\neq f_{14}$, $U$ and $T$.
So $U$ and $T$ represent a basis of $H^1(\mu_p,\mu_p)$.
\end{remark}

\section{Isomorphisms}\label{sec:iso}

\begin{lemma}\label{lem:filtration}
Every isomorphism $\mu_p\to\mu_{p'}$ maps each $F_s$ to itself.
\end{lemma}
\begin{proof}
We describe $F_s$ in terms of the bracket $[\ ,\ ]$ of $\mu_p$ in a way that does not
depend on $p$. We first show that for $s\ge3$
\begin{equation}\label{eq:Fs}
 F_s=[V,F_{s-1}]+[F_2,F_{s-2}].
\end{equation}
The right side $R_s$ is contained in $F_s$, and $R_{s+1}\subseteq R_s$. In $B$ we have
\begin{equation}\label{eq:gen}
 V_s=B(e_1,V_{s-1})+B(e_2,V_{s-2})\qquad(s\ge3).
\end{equation}
For $s\ne7,12,13$ already $B(e_1,V_{s-1})=V_s$, by the brackets of $e_1$ with $e_2,\dots,e_5$,
$f_7,\dots,f_{10}$ and $f_{13}$. For $s=7$ use $B(e_1,e_6)=5e_7$ and $B(e_2,e_5)=3e_7-f_7$. For
$s=13$ use $B(e_2,f_{11})=f_{13}$. Now \eqref{eq:gen} gives $F_s=R_s+F_{s+1}$. By descending
induction $F_{s+1}=R_{s+1}\subseteq R_s$, so $F_s=R_s$.

Let $\gamma_1=V$ and $\gamma_{i+1}=[V,\gamma_i]$ be the lower central series. We claim that
\[
 \gamma_2=F_3,\qquad\gamma_3=F_4,\qquad\gamma_4=F_5 .
\]
As $V=ke_1+F_2$, we have $[V,V]=[V,F_2]=F_3$, by \eqref{eq:Fs}.
As $F_2=ke_2+F_3$, we have $[F_2,F_2]\subseteq[V,F_3]$, and so $F_4=[V,F_3]=\gamma_3$. Next,
$\gamma_4=[V,F_4]\subseteq F_5$. By \eqref{eq:Fs}, $F_6=[V,F_5]+[F_2,F_4]\subseteq[V,F_4]$, and
$[e_1,e_4]\in3e_5+F_6$. So $F_5\subseteq[V,F_4]$.

It follows that
\[
 F_2=\{z\in V:[z,\gamma_2]\subseteq\gamma_4\}.
\]
Indeed $[F_2,F_3]\subseteq F_5$, and $F_2$ has codimension one, while $[e_1,e_3]\in2e_4+F_5$ is
not in $F_5$. Hence an isomorphism maps $F_2$ to $F_2$. It maps $F_1=V$ to itself, and then every $F_s$ to itself
by \eqref{eq:Fs} and induction on $s$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:family}\textup{(4)}]
One direction is \eqref{eq:scale}. Let $\varphi\colon\mu_p\to\mu_{p'}$ be an isomorphism. By Lemma~\ref{lem:filtration}
it induces a graded linear map $\bar\varphi$ of $V=\bigoplus F_s/F_{s+1}$, which is an automorphism of
$B$. Write $\bar\varphi(e_1)=\alpha e_1$ and $\bar\varphi(e_2)=\beta e_2$ with $\alpha,\beta\in k^*$. The
brackets $B(e_1,e_2)=e_3$, $B(e_1,e_3)=2e_4$ and $B(e_1,e_4)=3e_5$ show that $\bar\varphi$ multiplies $e_3$ by $\alpha\beta$
and $e_5$ by $\alpha^3\beta$. But $B(e_2,e_3)=e_5$, so $\alpha^3\beta=\alpha\beta^2$ and $\beta=\alpha^2$. Since $e_1$ and
$e_2$ generate $B$ by \eqref{eq:gen}, $\bar\varphi=S_\alpha$. We replace $\varphi$ by $S_\alpha^{-1}\varphi$ and $p'$ by
$\alpha^{-1}\cdot p'$. Then $\bar\varphi=1$, and we have to prove $p=p'$.

Suppose $p\ne p'$, and let $r$ be the least weight in which their parameters differ. Then
$\mu_p^{(j)}=\mu_{p'}^{(j)}$ for $j<r$, and $\mu_p^{(r)}-\mu_{p'}^{(r)}=L_r(p-p')$ by \eqref{eq:linear}.
We show that $\varphi$ can be chosen with
\begin{equation}\label{eq:phi}
 \varphi=1+h_r+(\text{terms of degree greater than }r),\qquad h_r\text{ of degree }r .
\end{equation}
Suppose that $\varphi=1+h_j+\cdots$ with $0<j<r$. In degree $j$ the identity
\begin{equation}\label{eq:iso}
 \varphi\,\mu_p(u,v)=\mu_{p'}(\varphi u,\varphi v)
\end{equation}
says that $\mu_p^{(j)}+\delta_Bh_j=\mu_{p'}^{(j)}$. So $h_j\in\Der B$. If $h_j\neq0$, choose by Lemma~\ref{lem:lift}
a derivation $H$ of $\mu_p$ with lowest component $h_j$. It is nilpotent, so $\exp(-H)$ is an automorphism of $\mu_p$, and
$\varphi\exp(-H)$ is an isomorphism $\mu_p\to\mu_{p'}$ of the form $1+(\text{terms of degree greater than }j)$. After
finitely many steps we obtain \eqref{eq:phi}.

Now the identity \eqref{eq:iso} in degree $r$ says that $L_r(p-p')+\delta_Bh_r=0$. By Lemma~\ref{lem:B}(2) the
parameters of weight $r$ in $p-p'$ are zero. This contradicts the choice of $r$.
\end{proof}

\begin{remark}
Let $k=\C$ and $p\ne0$. No nilpotent Lie algebra other than $\mu_p$ itself degenerates to $\mu_p$, because a proper
degeneration increases the dimension of the space of derivations, and $15$ is the least possible value.
Compare \cite[Corollary 5.4]{BST}. Still, the orbit of $\mu_p$ under $\operatorname{GL}_{14}(\C)$ is not open in the variety of nilpotent Lie brackets.
Otherwise the set of $p'\in\C^5$ with $\mu_{p'}\cong\mu_p$ would contain a neighborhood of $p$, but by (4) it is a curve.
\end{remark}

\section{Equality in general: reductions}\label{sec:red}

From here to Section~\ref{sec:comp} all Lie algebras are complex. For a nilpotent Lie algebra $\g$ of
dimension $n\ge2$ put $e(\g)=\dim\Der\g-n$. So $e(\g)\ge1$, and we study the case $e(\g)=1$.
We use the following notation throughout:
\[
 K=[\g,\g],\qquad M=[K,K],\qquad Z=Z(K),\qquad V=K/M .
\]
When $\g$ has two generators $x,y$ we also put
\[
 w=[x,y],\quad p=\ad(x)|_K,\quad q=\ad(y)|_K,\quad \m=(p,q),\quad H=pK+qK=\gamma_3\g,\quad B=Z(H),
\]
so that $[p,q]=\ad(w)|_K$. By the Jacobi identity, words in $p,q$ applied to $w$ span $K$, and $K=\C w\oplus H$.
The operators $p,q$ are simultaneously strictly triangular. They commute on $V$ and on $Z$, which are therefore
modules over the polynomial ring $S=\C[p,q]$, and $V$ is cyclic, generated by the image $\bar w$ of $w$.
A cyclic $S$-module of finite length on which $\m$ acts nilpotently and on which some linear form
generates the image of $\m$ is a single Jordan block for that form.

\begin{proposition}\label{prop:red}
Let $e(\g)=1$. Then $\g$ has two generators, $K$ has nilpotency class at least three, $Z\subseteq M$,
$\dim Z\ge2$ and $\dim Z/\m Z=1$. Every quotient $\gamma_iK/\gamma_{i+1}K$ with $\gamma_{i+2}K$
properly contained in $\gamma_{i+1}K$ has dimension at least two, and $\dim V\ge3$. Moreover
\begin{equation}\label{eq:trace}
 Z\cap[w,B]=\m Z .
\end{equation}
\end{proposition}

The proof takes the rest of this section.

\subsection*{Two generators}
Let $r=\dim\g/K$ and suppose $r\ge3$. Let $x_1,\dots,x_r$ be lifts of a basis of $\g/K$, put $C=C_\g(K)$, and let
$t_i$ act on $C$ by $\ad(x_i)$. These operators commute and are nilpotent, and their common kernel is $Z(\g)$.
Derivations that kill $K$ are the tuples $(b_i)\in C^r$ with $t_ib_j=t_jb_i$. These are the one-cocycles of the Koszul
complex of $C$. So they form a space of dimension $h+\dim C-\dim Z(\g)$, where $h$ is the dimension of its first cohomology.
The inner derivations restricted to $K$ have dimension $n-\dim C$. Hence $e(\g)\ge h-\dim Z(\g)$.
By duality $\dim Z(\g)$ and $h$ are the numbers of generators and of relations in a minimal presentation of $C^*$
over the local ring of $\C[t_1,\dots,t_r]$ at the origin. As $C^*$ has finite length, the ideal of maximal minors of the
presentation matrix has height $r$. This height is at most $h-\dim Z(\g)+1$ by the theorem of Eagon and
Northcott \cite{EN}. So $e(\g)\ge r-1\ge2$. Thus $r=2$.

\subsection*{$K$ is not abelian}
Let $r=2$ and let $K$ be abelian. If $n=2$ then $\dim\Der\g=4$, so let $n\ge3$. Then $K$ is a cyclic $S$-module. For $u,v\in K$ write
$pv-qu=f\,w$ with $f\in S$. The map $x\mapsto u$, $y\mapsto v$, acting on $K$ by $f$, is a derivation. So there
are $2(n-2)$ independent derivations with image in $K$. This is at least $n+2$ for $n\ge6$. For $n=3$ the
Heisenberg algebra has $6$ derivations. For $n=4$ we may choose $y$ with $qw=0$, and there are two independent
diagonal derivations. For $n=5$ either $K=\langle w,pw,qw\rangle$, or $K=\langle w,pw,p^2w\rangle$ and we can take
$qw\in\C p^2w$. In both cases there is a diagonal derivation that is nonzero on $\g/K$. So $e(\g)\ge2$ always.

\subsection*{Filiform algebras}
\begin{lemma}\label{lem:fil}
If $\g$ is nilpotent of class $n-1$, $n\ge6$ and $K$ is not abelian, then $e(\g)\ge2$.
\end{lemma}
\begin{proof}
For $n\ge10$ this is due to Fern\'andez Ouaridi and Omirov \cite[Lemma~3.2]{FO}, and for $n\ge7$ we use the same maps $T^r$ as they do. The cases $6\le n\le9$ are added here.

All quotients $\gamma_i\g/\gamma_{i+1}\g$ with $2\le i\le n-1$ are lines. So
$\{z:[z,\gamma_2\g]\subseteq\gamma_4\g\}$ is a hyperplane that contains $\gamma_2\g$. Take $e_2$ in it, outside
$\gamma_2\g$, and take $e_1$ outside finitely many hyperplanes, so that $T=\ad e_1$ maps each of these lines onto the next. Put $e_{i+1}=Te_i$
for $2\le i<n$ and $F_i=\langle e_i,\dots,e_n\rangle$. Then $F_i=\gamma_{i-1}\g$ for $i\ge3$, and $[e_2,e_3]\in F_5$.

Let $n=6$. The remaining brackets are $[e_2,e_3]=ae_5+be_6$, $[e_3,e_4]=ce_6$, $[e_2,e_4]=ae_6$ and
$[e_2,e_5]=-ce_6$. Pairs $(e_1,e_2)$ as above form a variety of dimension $6+5$. The group $\Aut\g$ acts
freely on it, and two pairs with the same $(a,b,c)$ lie in one orbit. So $\dim\Der\g=\dim\Aut\g\ge11-3=8$.

Let $n\ge7$. For $i,j\ge2$ we have $[e_i,e_j]\in F_{i+j-1}$. Let $h_{ij}$ be the coefficient of $e_{i+j-1}$,
for $i+j\le n+1$. Then $h_{ij}=h_{i+1,j}+h_{i,j+1}$ for $i+j\le n$, and $h_{23}=0$. Consider the least
$s=i+j$ for which some $h_{ij}\ne0$, and suppose $s\le n$. On this antidiagonal the entries alternate in sign, so $s=2m+1$ is odd,
$s\ge7$, and $d=h_{2,s-2}\ne0$. Going back from $h_{m+1,m+1}=0$ gives $h_{2,s-1}=(m-1)d$. In the Jacobi identity for
$e_2,e_3,e_{s-3}$ the coefficient of $e_s$ has the single term $h_{3,s-3}h_{2,s-1}=-(m-1)d^2\ne0$ up to sign, a contradiction. Hence
\begin{equation}\label{eq:fil}
 [e_i,e_j]\in F_{i+j}\quad(i,j\ge2),\qquad\text{except that possibly}\quad [e_i,e_{n+1-i}]=(-1)^i\alpha e_n .
\end{equation}
Consider the four maps $T^r$ with $n-5\le r\le n-2$. They satisfy the derivation rule on all pairs $(e_1,e_i)$.
On $(e_i,e_j)$ with $i,j\ge2$ every term lies in $F_{i+j+r}$, apart from exceptional terms when $i+j+r=n+1$.
So the rule can only fail on $(e_2,e_3)$, and on $(e_2,e_4)$ for $r=n-5$. In the second case the two exceptional
terms cancel. On $(e_2,e_3)$ the error lies in the line $F_n$. So a space of
combinations of dimension at least three consists of derivations. No nonzero combination is inner: an element that centralizes $e_1$ lies in $\langle e_1,e_n\rangle$
and acts on $e_2$ by a multiple of $T$, and $r\ge2$. So $\dim\Der\g\ge(n-1)+3$.
\end{proof}

\subsection*{The two outer actions}
From now on $e(\g)=1$, with generators $x,y$ and $K$ nonabelian. An element $a\in K\setminus H$ generates $K$ under $p,q$.
It is not central in $K$, since $Z\ne K$ is stable. We use this several times. Let
\[
 Q=\Der K/\ad K,\qquad P=\langle p,q\rangle\subseteq Q .
\]
\emph{$P$ is a plane, and $C_\g(K)=Z$.} Otherwise we can change $x$ so that $p=0$. Then $w$, which still lies outside $H$, is central in $K$.

Apply Proposition~\ref{prop:count} with $I=K$. It gives $\dim Z/\m Z=1$, and
\begin{equation}\label{eq:inner}
 \text{the restriction to $K$ of every derivation of $\g$ is $\ad(z)|_K$ for some $z\in\g$.}
\end{equation}

\emph{$\m Z\ne0$.} The second center $Z_2(K)\ne Z$ is stable. So there is $u\in Z_2(K)\setminus Z$ with $pu,qu\in Z$. Then
$\ad(u)|_K$ commutes with $p$ and $q$ and is not zero, so $[w,u]\ne0$. But $[w,u]=p(qu)-q(pu)\in\m Z$.
Hence $\dim Z\ge2$.

For $b\in B$ let $T_b\colon K\to K$ be the map with $T_bw=b$ and $T_bH=0$. It is a derivation. Put $F=\ad(w)|_B$. Since $pw,qw\in H$, the
operators $p,q$ on $B$ commute with $F$, and $\ker F=Z$.

\begin{lemma}\label{lem:c}
Let $z_0$ generate $Z$ modulo $\m Z$, and let $c\in Q$ be the class of $T_{z_0}$. Then \eqref{eq:trace} holds,
$c\notin P$, and the common kernel of $\ad p,\ad q$ on $Q/P$ is the line spanned by $c$. In particular every nonzero subspace of $Q/P$ that is stable
under $P$ contains $c$.
Moreover $T_z$ is inner for $z\in\m Z$.
\end{lemma}
\begin{proof}
Let $D\in\Der K$ represent a class in the common kernel. So
\[
 [D,p]=m_{11}p+m_{21}q+\ad u,\qquad [D,q]=m_{12}p+m_{22}q+\ad v\qquad(u,v\in K).
\]
Extend $D$ to $\g$ by $x\mapsto m_{11}x+m_{21}y+u$, $y\mapsto m_{12}x+m_{22}y+v$. This is a derivation if and
only if
\[
 \omega=Dw-(m_{11}+m_{22})w-pv+qu
\]
vanishes. Bracketing with $K$ shows $\omega\in Z$. The elements $u,v$ can be changed by elements of $Z$, which
changes $\omega$ by any element of $\m Z$. So there is one linear condition, and by \eqref{eq:inner} the classes that satisfy it lie in $P$.
Hence the common kernel has dimension at most one, and $\omega\notin\m Z$ if $D\notin P$.

An element of $K$ that centralizes $H$ lies in $B$, as otherwise it would be central in $K$. So $T_b$ is inner if and only if $b\in FB$.
No $T_b$ with $b\notin FB$ lies in $P$. Otherwise we could change $x$ so that $p=T_b$. Then $[p,q]$ kills $H$ and the new $w$ is central in $K$.
Also $[T_b,p]=-T_{pb}$ and $[T_b,q]=-T_{qb}$. So $B/FB$ embeds in $Q/P$ as a module, up to sign. It has dimension $\dim Z>0$.
Thus its common kernel is a line, spanned by the class of some $b_0$, and this line is the common kernel of $Q/P$.

We have $Z\not\subseteq FB$. Otherwise all Jordan blocks of $F$ have size at least two, and $B/F^2B$ is a free module of positive
rank over $\C[f]/(f^2)$, where $f$ acts by $F$. On it $[p,q]=f$, which contradicts the vanishing of the trace of a commutator. So the image of
$Z$ in $B/FB$ is nonzero and we may take $b_0\in Z$. Put $A=Z\cap FB$. So $pb_0,qb_0\in A$.
Choose a linear map $\sigma\colon A\to B$ with $F\sigma=1$, and put $d_p=p\sigma-\sigma p$, $d_q=q\sigma-\sigma q$. They map $A$ to $Z$.
On $A$ we have
\[
 [p,d_q]-[q,d_p]=[p,q]\sigma-\sigma[p,q]=F\sigma=1 .
\]
Extend $d_p,d_q$ to linear maps $Z\to Z$ and put $N=1-[p,d_q]+[q,d_p]$ on $Z$. Then $NA=0$.
For $D=T_{b_0}$ we can take $u=\sigma(pb_0)$ and $v=\sigma(qb_0)$, which gives
\[
 \omega=b_0-p\sigma(qb_0)+q\sigma(pb_0)\equiv Nb_0\pmod{\m Z}.
\]
Choose $\rho\in S$ with $\rho z_0=b_0$. As $\rho$ commutes with $p,q$ on $Z$, $\operatorname{tr}(N\rho)=\operatorname{tr}\rho=\rho(0)\dim Z$.
But $\rho\,\m Z=\m Sb_0\subseteq A$, so $N\rho$ kills $\m Z$ and its trace is the coefficient of $z_0$ in $Nb_0$ modulo $\m Z$.
Hence $\omega\equiv\dim Z\cdot b_0$ modulo $\m Z$. Since $\omega\notin\m Z$, also $b_0\notin\m Z$.
So $b_0$ generates $Z$, and $\m Z\subseteq A\subsetneq Z$ gives $A=\m Z$, which is \eqref{eq:trace}. We may take $b_0=z_0$, modulo $\m Z\subseteq FB$.
\end{proof}

\subsection*{$\dim M\ge2$}
Suppose $\dim M=1$. Then $M$ is central in $\g$. By \eqref{eq:trace}, $0\ne\m Z\subseteq M$. So $\m Z=M$ and
$\dim Z=2$. On $W=K/Z$ the bracket gives a nondegenerate alternating form $\beta$ with values in $M$. The operators $p,q$ on $W$
commute and are skew for $\beta$. For $t\in\langle x,y\rangle$ the map $\ad(t)^3$ is a derivation of $\g$, because
the two middle terms in the Leibniz formula add up to $3\ad(t)[\ad(t)a,\ad(t)b]\in\ad(t)M=0$. By \eqref{eq:inner} the cube of every
linear combination of $p,q$ on $W$ is again a linear combination of $p,q$.

\emph{A general combination of $p$ and $q$ is a single Jordan block on $W$.} Let $J$ be the ideal generated by $p,q$ in the algebra
generated by $1,p,q$ on $W$. If $\dim J/J^2\le1$ this is clear. If $\dim J/J^2=2$, then $\langle p,q\rangle\cap J^2=0$, so all these cubes
vanish and $J^3=0$ by polarization. For $s,t\in\langle p,q\rangle$ the operator $st$ is self-adjoint, so $\beta(\bar w,st\bar w)=0$, and
$\beta(JW,st\bar w)=0$ since $J^3=0$. So $J^2\bar w=0$ and $J^2=0$. Then $JW$ is isotropic of codimension one. So $\dim W\le2$. But $\dim J/J^2=2$ and $J^2=0$ give $\dim JW=2$ and $\dim W=3$, a contradiction.

Put $d=\dim W$, which is even. Choose $x$ so that $p$ is a single block on $W$ and $pZ\ne0$. Write $q=f_1p+f_2p^2+\cdots$ on $W$. The vector $p^{d-1}\bar w$
is orthogonal to $pW$, so $[w,p^{d-1}w]\ne0$. We compute this as $(pq-qp)p^{d-1}w$. Modulo $M$ the operators commute and $qw-f(p)w\in Z$.
Also $p^dw\in Z$ and $pZ\subseteq M$. So $qp^{d-1}w\equiv f_1p^dw$ modulo $M$, and
\[
 0\ne[w,p^{d-1}w]=(f_1p-q)p^dw .
\]
Hence $p^dw\in Z\setminus M$ and $p^{d+1}w\ne0$. Since $n=d+4$, the class of $\g$ is $n-1$. This contradicts Lemma~\ref{lem:fil}.

\subsection*{$Z\subseteq M$}
Suppose $Z\not\subseteq M$. By \eqref{eq:trace}, $\m Z\subseteq Z\cap M$, so $Z\cap M=\m Z$ and $z_0\notin M$.
Let $\phi$ be the linear form on $V$ with $\phi(\bar w)=1$ and $\phi(\m V)=0$. We regard maps $V\to Z$ as derivations of $K$
that kill $M$. Then $T_z=\phi\otimes z$ for $z\in Z$, and $\phi\otimes z$ is inner for $z\in\m Z$.
Let $A\subseteq Q$ be the image of $\Hom(V,Z\cap M)$. It is stable under $P$. It is not zero, because inner derivations kill $z_0$.

\emph{Some nonzero element of $P$ is represented by a map $K\to Z$ that kills $M$.} This is clear if $P\cap A\ne0$. If not, $A$ embeds in $Q/P$ and its image
contains $c$ by Lemma~\ref{lem:c}. So $a-c\in P$ for some $a\in A$. This element is not zero, since $c$ acts on $V$ by $\phi\otimes\bar z_0\ne0$
and $A$ acts on $V$ by zero.

Choose $x$ so that $p$ is this map. Then $[w,K]=[p,q]K\subseteq Z$. So $w\in Z_2(K)$, hence $K=Z_2(K)$ and $M\subseteq Z$. Put
$u=\dim V$ and $m=\dim M\ge2$. Since $\bigwedge^2V$ maps onto $M$, $u\ge3$. All inner derivations lie in $\Hom(V,M)$ and have dimension $\dim K/Z=u-1$. So $\dim A=um-u+1$.

\emph{$P\cap A=0$.} Otherwise we can choose $p\in A$. Then $p$ is zero on $V$ and $q$ is a single block on $V$, of rank $u-1\ge2$. As $\dim A>2$, the image of $A$ in $Q/P$
is not zero, so $c\in A+P$. On $V$ this says that $c$, of rank one, is a multiple of $q$, a contradiction.

So we can take $p=c-a$ with $a\in\Hom(V,M)$. For $f\in\Hom(V,M)$ we get $[p,f]=-\phi\otimes f(\bar z_0)$, which is inner. So $p$ acts on
$A\subseteq Q/P$ by zero, and by Lemma~\ref{lem:c} $q$ acts on $A$ by a single block. But on $\Hom(V,M)$
\[
 \ad(q)^{u+m-2}f=\pm\tbinom{u+m-2}{u-1}\,q^{m-1}f\,q^{u-1} .
\]
This is zero unless $q$ is a single block on $V$. In that case $q^{u-1}$ kills $qV=\ker\phi$, and the right side has the form $\phi\otimes z$ with $z\in M=\m Z$,
so it is inner. Hence $\dim A\le u+m-2$. But $\dim A-(u+m-2)=(u-1)(m-2)+1>0$, a contradiction.

\subsection*{$K$ does not have class two}
Suppose it does. Then $Z=M$. Put $z=\dim Z\ge2$ and $u=\dim V\ge3$. By \eqref{eq:trace}, $FB=\m Z$, so $F$ induces an isomorphism of
$S$-modules
\begin{equation}\label{eq:L}
 B/Z\;\longrightarrow\;\m Z,\qquad B/Z\subseteq\m V .
\end{equation}
The inclusion is proper: otherwise $H$ is abelian and $M=[w,H]=\m Z$. Hence $u>z$.

\emph{Step 1. No linear combination of $p,q$ is a single Jordan block on $V$.}
Otherwise a general one is. By \eqref{eq:L} it is a single block on $\m Z$, and then a general one is a single block on $Z$ as well. Let $p$ be such a combination,
$e_j=p^jw$ and $s=u-z+1\ge2$. On $V$ we have $q=f(p)$ for a polynomial $f$ without constant term. By \eqref{eq:L} the same holds on $\m Z$, and $q-f(p)$ maps $K$ to $Z$.
The submodule $B/Z$ is spanned by the images of $e_s,\dots,e_{u-1}$. So
\[
 [w,e_j]=p^{j-s}[w,e_s]\quad(s\le j<u),\qquad [w,e_s]\equiv C\,pz_0\pmod{p^2Z},\quad C\ne0 .
\]
Let $[w,e_{s-1}]\equiv\lambda z_0$ modulo $pZ$. By the derivation rule for $p$, $[e_i,e_{s-1-i}]\equiv(-1)^i\lambda z_0$ modulo $pZ$. If
$[e_i,e_{s-i}]\equiv\mu_i\,pz_0$ modulo $p^2Z$, then $\mu_0=C$ and $\mu_i+\mu_{i+1}=(-1)^i\lambda$, so $\mu_i=(-1)^i(C-i\lambda)$.
If $s$ is odd, $\lambda=0$ by antisymmetry. If $s$ is even, $\mu_s=-\mu_0$ gives $C=s\lambda/2$. In both cases $(z-1)C+\lambda\ne0$. Since $p^uZ=0$,
\[
 (q-f(p))e_u=-\sum_{j=0}^{u-1}p^{u-1-j}[w,e_j]=-\big((z-1)C+\lambda\big)p^{z-1}z_0\ne0 .
\]
The terms with $j<s-1$ vanish because $p^zZ=0$. As $e_u\in Z$ and $q-f(p)$ kills $\m Z$, $e_u$ generates $Z$.
So $p^{u+z-1}w\ne0$ and $\g$ has class $n-1$, where $n=u+z+2\ge7$. This contradicts Lemma~\ref{lem:fil}.

\emph{Step 2.} Consequently
\begin{equation}\label{eq:ann}
 \operatorname{Ann}_SV\subseteq\m^2 .
\end{equation}
Otherwise one linear form generates the image of $\m$ on $V$ by Nakayama's lemma, and acts by a single block. In particular $P$ acts faithfully on $V$. So
$A=\Hom(V,Z)/\ad V$, which acts on $V$ by zero, embeds in $Q/P$. We have $\dim A=u(z-1)$. By Lemma~\ref{lem:c} the common kernel of $A$ is the line of $c$, so $A^*$ is cyclic.

\emph{Step 3. $z\ne2$.} Let $z=2$. If $v\in V$ is killed by $\m$, then $\ad(v)\colon V\to Z$ commutes with $p,q$, so it is determined by $[v,w]$. Lifting $v$ to $K$, we have
$[w,v]=p(qv)-q(pv)\in\m Z$. Hence the common kernel of $V$ is a line. By \eqref{eq:L} it is $B/Z$. Choose $x,y$ with $pz_0=z_1$, $qZ=0$, where $z_0,z_1$ is a basis of $Z$.
Choose a linear complement of $Z$ in $K$ that contains $w$, identify it with $V$, and write
\[
 pa=\bar pa+h_0(a)z_0+h_1(a)z_1,\quad qa=\bar qa+k_0(a)z_0+k_1(a)z_1,\quad [w,a]=\lambda(a)z_0+\mu(a)z_1 .
\]
Then $[p,q]=\ad w$ gives
\[
 \lambda(a)=h_0(qa)-k_0(pa),\qquad \mu(a)=h_1(qa)-k_1(pa)+k_0(a).
\]
Let $v$ span the common kernel of $V$. Then $\mu(v)=k_0(v)\ne0$. Subtracting a multiple of $y$ from $x$ we get $h_0(v)=0$. Let $d$ be the largest number with $\m^dV\ne0$.
So $\m^dV=\C v$. For $t=p^iq^{d-i}$ this gives $i\,\lambda(p^{i-1}q^{d-i}\bar w)=-i\,\mu(t\bar w)$. Moving the operators from one argument to the other in $[t\bar w,w]$ gives, for the coefficient of $z_1$,
\[
 -\mu(t\bar w)=(-1)^d\big(\mu(t\bar w)-i\lambda(p^{i-1}q^{d-i}\bar w)\big)=(-1)^d(1+i)\mu(t\bar w).
\]
So $t\bar w\ne0$ only if $i=0$ and $d$ is odd. Hence $q^dV\ne0$. If $d=1$ then $\m V$ is the common kernel and $u=2$, which is false. So $q^3V\ne0$.

Since $q$ kills $M$, we have $[qa,b]=-[a,qb]$ on $K$. So $q^3$ is a derivation of $K$, and
\[
 [p,q^3]=\ad(w)q^2+q\ad(w)q+q^2\ad(w)=\ad(w)q^2=\ad(q^2w).
\]
By Lemma~\ref{lem:c}, $q^3$ is a combination of $c,p,q$ and an inner derivation. On $V$ this says that $q^3$ is a linear combination of $p$ and $q$. By \eqref{eq:ann} this combination is zero. So $q^3V=0$, a contradiction.

\emph{Step 4. $z\ge3$ is impossible.} Let $Z^{\m}=\{a\in Z:\m a=0\}$ and $s=\dim Z^{\m}$. Let $A_0\subseteq A$ be the image of $\Hom(V,Z^{\m})$. Its dual is a cyclic submodule of a sum of $s$ copies of $V$,
with signs changed, so $\dim A_0\le\dim S/\operatorname{Ann}_SV=u$. On the other hand $[K,K]=Z\not\subseteq Z^{\m}$, so the inner derivations with values in $Z^{\m}$ have dimension less than $u$, and $\dim A_0>us-u$.
So $s=1$. As $\dim\m Z\ge2$, it follows that $\m^2Z\ne0$.

Write $A^*=S/J$. Each linear form acts on $\Hom(V,Z)$ with $(u+z-1)$st power zero, and $\dim A=u(z-1)>u+z-1$. So no linear form is a single block on $A^*$, and $J\subseteq\m^2$.
Dually, for any numbers $r,t$ there is $a\in A$ with $[p,a]=rc$ and $[q,a]=tc$.

The last nonzero power $\m^jZ$ has $j\ge2$ and lies in $Z^{\m}$. By \eqref{eq:L} a nonzero vector in it corresponds to $0\ne v\in\m(B/Z)\subseteq\m^2V$ with $\m v=0$. Lift $v$ to $b\in B$. Then $pb,qb\in Z$, so by Lemma~\ref{lem:c} $[T_b,p]$ and $[T_b,q]$ are multiples of $c$.
Subtracting a suitable $a\in A$ gives an element of the common kernel of $Q/P$. Hence $T_b\in A+\C c+P$. On $V$ this says that $T_b$ is a linear combination $\ell$ of $p,q$. So $\ell\bar w=v\in\m^2V$.
By \eqref{eq:ann}, $\ell=0$ and $v=0$, a contradiction. So $K$ has class at least three.

\subsection*{The layers}
Put $U_i=\gamma_iK/\gamma_{i+1}K$. The space $U_{i+1}$ is spanned by brackets $[k,a]$ with $k\in K$, $a\in U_i$. By the derivation rule $[pk,a]\equiv-[k,pa]$
modulo $\m U_{i+1}$, and similarly for $q$. As $w$ generates $K$, the map $U_i\to U_{i+1}/\m U_{i+1}$, $a\mapsto[w,a]$, is onto. If $pa=qa=0$ in $U_i$, then
$[w,a]=p(qa)-q(pa)\in\m U_{i+1}$. So if $\dim U_i=1$ this map is zero, $U_{i+1}=\m U_{i+1}$, and $U_{i+1}=0$. This is the statement about layers.
In particular $\dim U_2\ge2$, and since $\bigwedge^2V$ maps onto $U_2$, $\dim V\ge3$. This proves Proposition~\ref{prop:red}.\qed

\section{The second derived algebra}\label{sec:derived}

\begin{proposition}\label{prop:abelian}
Let $\g$ be a nilpotent Lie algebra with two generators and $[M,M]\ne0$. Then $n\ge14$, and if $n=14$ then $e(\g)\ge2$.
\end{proposition}

Let $\gamma_i=\gamma_i\g$, $L_i=\gamma_i/\gamma_{i+1}$, $L=\bigoplus L_i$ the associated graded Lie algebra, and $c$ the class of $\g$.
In this section $p,q$ also denote the brackets with $x,y$ on $L$, and
\[
 w=[x,y],\qquad a=pw,\qquad b=qw .
\]
So $L_{i+1}=pL_i+qL_i$, $\dim L_2=1$, $L_3=\langle a,b\rangle$, and $L_4$ is spanned by $pa$, $pb=qa$, $qb$.
We use $[p,q]=\ad w$ without comment. We have $M\subseteq\gamma_5$, and its image in $L_5$ is $F=[w,L_3]$. A vector
of $L_i$ that is killed by $p$ and $q$ is central in $L$; we call it a \emph{central vector of $L_i$}. If $L_i$ is a line and $L_{i+1}\ne0$, it has none.

Since $[M,M]\ne0$, $c\ge10$. If $\dim F\le1$ then $[M,M]=[M,M\cap\gamma_6]$, so $c\ge11$.

\subsection*{Three calculations in $L$}
\emph{(A) Suppose $\dim L_3=2$, $\dim L_4=1$ and $\dim F=2$. Then $L_6=\C t$ with $p^2t=q^2t=0$ and $pqt=qpt$, and $F$ is spanned by $ps,qs$ where $L_4=\C s$.
If also $\dim L_7\le1$, then $L_8=0$.}
The products $pa,pb=qa,qb$ give a symmetric bilinear form on $\langle x,y\rangle$ with values in $L_4$. If $y$ is in its radical, then $[w,b]=pqb-qpb=0$ and
$\dim F\le1$. So the form is nondegenerate and we can choose $pa=qb=0$ and $pb=qa=s$. Put $d=ps$ and $e=qs$. Then $[w,a]=d$, $[w,b]=-e$. Applying $p$ and $q$ to
these gives $pd=qe=0$, $-pe=[a,b]+[w,s]$ and $qd=-[a,b]+[w,s]$. As $[w,s]=pe-qd$, we get $pe=qd=:t$ and $[w,s]=0$.
Next $[w,d]=pt$ and $[w,e]=-qt$, and $[w,s]=0$ gives $[a,s]=-pt$ and $[b,s]=qt$. Applying $p$ to $[w,d]$ and to $[a,s]$ gives $p^2t=[a,d]=-p^2t$.
In the same way $q^2t=0$. Applying $q$ to $[a,s]$ gives $[a,e]=-qpt$. So $-pqt=p[w,e]=[a,e]+[w,t]=pqt-2qpt$, that is, $pqt=qpt$.
Now $L_8=\C pqt$. Suppose $\dim L_7\le1$. If $pt$ and $qt$ are both nonzero they are proportional, and $pqt$ is a multiple of $p^2t=0$. If one is zero, then
$pqt=qpt=0$. So $L_8=0$.

\emph{(B) Suppose $\dim L_3=2$, $\dim L_4=\dim L_5=1$ and $L_6\ne0$. Then $F=0$.} For general $x$ we have $pa\ne0$ and $pL_4\ne0$. Choose $y$ orthogonal to $x$ for the symmetric form. So
$pa=s$, $pb=qa=0$, $qb=\beta s$, $ps=d\ne0$, $qs=\rho d$. Then $[w,a]=-\rho d$ and $[w,b]=\beta d$. Applying $p$ to the first gives $[w,s]=-\rho pd$. Since $[w,s]=\rho pd-qd$, we have $qd=2\rho pd$, so $pd\ne0$.
Applying $q$ to the second gives $2\beta\rho=-\beta\rho$. The remaining two give $[a,b]=\beta pd=\rho qd=2\rho^2pd$. So $\beta\rho=0$ and $\beta=2\rho^2$. Hence $\rho=\beta=0$ and $F=0$.

\emph{(C) Suppose $\dim L_3=1$, $F\ne0$ and $L_6\ne0$.} Choose $y$ with $b=0$. Then $qa=pb=0$. Put
\[
 s=pa,\quad d=ps,\quad f=[w,a]=-qs,\quad t=pf=[w,s];\qquad\text{then}\quad qf=0,\quad qd=-2t .
\]
So $L_4=\C s$, $L_5=\langle d,f\rangle$ and $F=\C f$. If $\dim L_5=1$ then $d\in\C f$, so $t=0$ and $L_6=0$, which is excluded. Hence $\dim L_5=2$. \emph{If moreover $\dim L_6=\dim L_7=1$ and $L_8\ne0$, then $t=0$, so $f$ is central in $L$.}
Suppose $t\ne0$. Replacing $x$ by $x+\lambda y$ changes none of $w,a,s,f,t$, and replaces $d$ by $d-\lambda f$ and $pd$ by $pd-3\lambda t$. So we may assume $pd=0$. Then
$[w,d]=-2pt$, and $pt=p[w,s]=[a,s]+[w,d]$ gives $[a,s]=3pt$. Applying $p$ to both gives $-2p^2t=[a,d]=3p^2t$, so $p^2t=0$. Also $[w,f]=-qt$, and applying $q$ gives $q^2t=0$.
Applying $q$ to $[a,s]$ gives $[a,f]=-3qpt$. So $-pqt=p[w,f]=[a,f]+[w,t]=pqt-4qpt$, that is, $pqt=2qpt$. As in (A), $L_8=0$, a contradiction.

\subsection*{Dimension at most $13$}
Let $n\le13$ and $[M,M]\ne0$. Since $\sum_{i\ge2}\dim L_i=n-2$,
\[
 \textstyle\sum_{i=2}^c(\dim L_i-1)\le12-c .
\]
Let $c=10$. Then $\dim F=2$, so $\dim L_3=\dim L_5=2$ and all other $L_i$ with $i\ge2$ are lines. This contradicts (A).

Let $c\ge11$. At most one $L_i$ with $i\ge2$ has dimension two. So $\dim F\le1$. If $F=0$ then $M\subseteq\gamma_6$ and $[M,M]\subseteq\gamma_{12}$, so $c=12$; then $L_6$ is a line and
$[M,M]\subseteq\gamma_{13}=0$. So $\dim F=1$. By (B), $\dim L_3=1$. By (C), $\dim L_5=2$, so $c=11$ and the other $L_i$ are lines, and $f$ is central in $L$.
But $[M,M]=[\tilde f,M\cap\gamma_6]$ for a lift $\tilde f\in M$ of $f$, and its image in $L_{11}$ lies in $[f,L_6]=0$. So $[M,M]=0$, a contradiction.

\subsection*{Dimension $14$: two counts}
Let $n=14$ and $[M,M]\ne0$. For a line $\ell\subseteq Z(\g)$ the second derived algebra of $\g/\ell$ is abelian by the first part. So
$Z(\g)=[M,M]$ is a line. We shall exhibit three derivations that are independent modulo inner ones. A pair $(u,v)\in\g^2$ defines a derivation from the free Lie algebra on $x,y$ to
$\g$ with $x\mapsto u$, $y\mapsto v$. It gives a derivation of $\g$ if it kills the relations of $\g$. If $u,v\in\gamma_j$, words of length $l$ are mapped to $\gamma_{j+l-1}$.

\emph{Count 1.} If $\dim L_3=2$, all relations lie in length at least four. So every pair in $\gamma_{c-2}$ gives a derivation.

\emph{Count 2.} Let $c=11$, $\dim L_3=\dim L_4=1$ and $\dim L_5=2$. Choose $b=0$ in $L_3$ and a relation $R$ with leading term $[y,[x,y]]$.
In the free Lie algebra modulo $R$ and words of length six, the graded pieces have dimensions at most $2,1,1,1,2$, by the spanning sets in (C). These are the dimensions of $L_1,\dots,L_5$.
So all relations lie in the ideal generated by $R$ and the words of length six. A pair in $\gamma_7$ kills words of length six, and it gives a derivation if it kills $R$.
This is a condition in $\gamma_9$. So we obtain a space of derivations of dimension at least $2\dim\gamma_7-\dim\gamma_9$.

\emph{Inner derivations.} If no $L_i$ with $i<j-1$ has a central vector, then the inner derivations that map $x,y$ to $\gamma_j$ are those of elements of $\gamma_{j-1}$. They form a space of dimension
$\dim\gamma_{j-1}-1$.

\subsection*{Dimension $14$: the cases}
Now $\sum_{i=2}^c(\dim L_i-1)=13-c$. If $c=13$ then $e(\g)\ge2$ by Lemma~\ref{lem:fil}.

\emph{Class $10$.} Here $[M,M]=[F,F]\ne0$ in $L_{10}$, so $\dim F=2$, $\dim L_3=\dim L_5=2$, and one more $L_i$ has dimension two. (If $\dim L_5=3$, then $\dim L_4=2$ and the sum would be at least $4>3$.) Since $[F,F]\ne0$, $F=L_5$ has no central vector.

If $\dim L_4=1$, then (A) shows that $L_7$ is the other plane. The form in (A) is nondegenerate, so $L_3$ has no central vector. Take pairs in $\gamma_7$. They kill words of length five.
Modulo such words the relations are spanned by two relations of length four, and each is mapped to $\gamma_{10}$, which is a line. So the number of outer derivations is at least
$2\cdot5-2-(6-1)=3$.

If $\dim L_4=2$, the other $L_i$ with $i\ge6$ are lines. A central vector of $L_3$, taken as $b$, would give $L_4=\C pa$. If $L_4$ had a central vector, dividing $L$ by it would give an algebra as in (A) with $\dim L_7=1$ and $L_8\ne0$.
So there are no central vectors in layers below the seventh. Count 1 gives at least $2\dim\gamma_8-(\dim\gamma_7-1)=6-3=3$.

\emph{Classes $11$ and $12$ with $F=0$.} Then $M\subseteq\gamma_6$, so $c=12$, and the image of $M$ in $L_6$ has dimension at least two. So $L_3,L_4,L_5$ are lines. Choose $b=0$ in $L_3$. Modulo $\gamma_5$, $K$ is
spanned by $w$, $\tilde a=[x,w]$ and $[x,\tilde a]$. So $M$ is spanned modulo $\gamma_7$ by $[w,\tilde a]$ and $[w,[x,\tilde a]]=[x,[w,\tilde a]]\in\gamma_7$. So the image of $M$ in $L_6$ is at most a line, a contradiction.

\emph{Classes $11$ and $12$ with $\dim L_3=2$ and $F\ne0$.} If $\dim L_5=1$, then $\dim L_4=2$ by (B). Otherwise $\dim L_5=2$. In both cases $c=11$ and all other $L_i$ with $i\ge2$ are lines. In the second case $\dim F=1$ by (A),
and in the first this is clear. So $[M,M]\ne0$ means $[f,L_6]\ne0$ in $L_{11}$, where $F=\C f$. Since $f$ is not central, the line $L_6$ equals $pF+qF$, which lies in the second derived algebra of $L$. So
$L$ itself has nonabelian second derived algebra, and this stays true if we divide by a central vector of $L_i$ with $i<11$. By the first part, there are no such vectors.
Suppose $\dim L_5=2$. Then $L_4$ is a line, and its symmetric form is nondegenerate, as otherwise $L_3$ has a central vector. But then $\dim F=2$ by the calculation in (A), a contradiction. So $\dim L_4=2$ and $\dim L_5=1$, and
Count 1 gives at least $2\dim\gamma_9-(\dim\gamma_8-1)=6-3=3$.

\emph{Classes $11$ and $12$ with $\dim L_3=1$ and $F\ne0$.} We use the notation of (C). So $\dim L_4=1$ and $\dim L_5=2$. Modulo $\gamma_7$, $M$ is spanned by lifts of $f$ and $t$, by the argument used for $F=0$.
Suppose first that $L_6$ and $L_7$ are lines. Then $t=0$ and $f$ is central in $L$. So $M\cap\gamma_6\subseteq\gamma_7$. If $c=11$, $[M,M]\subseteq\gamma_{12}=0$. If $c=12$, $[M,M]\subseteq\gamma_{13}=0$ because $[f,L_7]=0$.
This is a contradiction. So $c=11$, and one of $L_6,L_7$ is a plane.

Let $\dim L_7=2$. Then $L_6$ is a line, $[f,L_6]\ne0$, and as in the previous case there are no central vectors in layers below the last. Count 2 gives at least
$2\dim\gamma_7-\dim\gamma_9-(\dim\gamma_6-1)=12-3-6=3$.

Let $\dim L_6=2$. Then $L_7,\dots,L_{11}$ are lines, and $[M,M]\ne0$ means $[f,t]\ne0$. So $t\ne0$ is not central. Adding a multiple of $y$ to $x$, which does not change $w,a,s,f,t$, we can assume that $pt\ne0$ and that $p$ maps $L_i$ onto $L_{i+1}$ for $7\le i\le10$.
We have $qt=-[w,f]$, so $q^2t=0$. Suppose $qt\ne0$. Then $qL_7=0$, so $[a,f]=-q[a,s]=0$, and $-pqt=p[w,f]=[a,f]+[w,t]=pqt$. So $pqt=0$, which is false. Hence $qt=0$.
Put $e_i=p^{i+1}t\in L_{7+i}$ for $0\le i\le4$ and $qe_i=\lambda_ie_{i+1}$ for $i\le3$. Then
\[
 [w,t]=-\lambda_0e_1,\qquad[a,t]=(\lambda_1-2\lambda_0)e_2,\qquad[s,t]=(-3\lambda_0+3\lambda_1-\lambda_2)e_3 .
\]
Applying $q$ to the first two gives $\lambda_0\lambda_1=0$ and $(\lambda_1-2\lambda_0)\lambda_2=0$. If $\lambda_0=\lambda_1=0$, then $w$ and $a$ centralize $t$, and so does $f=[w,a]$, a contradiction. So $\lambda_2=0$.
From $[w,f]=0$ we get $[a,f]=-[w,t]=\lambda_0e_1$ and $[s,f]=p[a,f]-[a,t]=(3\lambda_0-\lambda_1)e_2$. As $[s,d]\in\C e_2$ is killed by $q$, $0=-[f,d]-2[s,t]$, so $[d,f]=2[s,t]$. Hence
\[
 (3\lambda_0-\lambda_1)e_3=p[s,f]=[d,f]+[s,t]=3[s,t]=(-9\lambda_0+9\lambda_1)e_3 .
\]
So $12\lambda_0=10\lambda_1$, and with $\lambda_0\lambda_1=0$ both vanish, a contradiction. This proves Proposition~\ref{prop:abelian}.\qed

\section{The center of the commutator subalgebra}\label{sec:center}

\begin{proposition}\label{prop:center}
Let $n\le14$ and $e(\g)=1$. Then $M$ is abelian and $\dim Z=2$.
\end{proposition}

The first statement is Proposition~\ref{prop:abelian}, and $\dim Z\ge2$ by Proposition~\ref{prop:red}. In this section we assume $z=\dim Z\ge3$ and derive a contradiction. Let
$Z_i=Z_i(K)$ be the upper central series of $K$ and put
\[
 W=Z_2/Z,\quad \bar K=K/Z_2,\quad D=\operatorname{im}(W\to V),\quad R=\ker(W\to V)=(M\cap Z_2)/Z,
\]
\[
 u=\dim V,\quad l=\dim W,\quad d=\dim D,\quad k=\dim\bar K,\quad t=\dim\,[\bar K,\bar K].
\]
Then
\begin{equation}\label{eq:dims}
 z+l+k=n-2\le12,\qquad \dim V/D=k-t,\qquad u=k-t+d\ge3,\qquad \dim R=l-d .
\end{equation}
Since $[M,K]=\gamma_3K$ and $[Z_2,K]\subseteq Z$, the bracket gives a surjection of $S$-modules
\begin{equation}\label{eq:wedge}
 \textstyle\bigwedge^2(V/D)\longrightarrow M/(\gamma_3K+Z).
\end{equation}
The Lie algebra $\bar K$ is the commutator subalgebra of $\g/Z_2$. The proof of $\m Z\ne0$ in Section~\ref{sec:red} and the statement on layers there
hold for the commutator subalgebra of every nilpotent Lie algebra with two generators. So if $\bar K$ is not abelian, then $\dim Z(\bar K)\ge2$ and $k\ge4$. If $\bar K$ has class at least three, its layers have
dimensions at least $3,2,1$ and $k\ge6$. In any case $k\ge2$.

\subsection*{Maps from $V$ to $Z$}
By the Jacobi identity $Z_2$ centralizes $M$. So $b\mapsto[b,\cdot\,]$ embeds $W$ into $\Hom(V,Z)$, on which $S$ acts by commutators.
Let $\phi$ be the linear form on $V$ with $\phi(\bar w)=1$ and $\phi(\m V)=0$, and let $z_0$ generate $Z$. By Lemma~\ref{lem:c}, $W$ contains $\phi\otimes\m Z$ but not $c=\phi\otimes z_0$.

\emph{(i) A derivation of $K$ that kills $M$ and whose class lies in $P$ is inner.} Otherwise we can change $x$, also by an element of $K$, so that this derivation is $p$. Then $w$ centralizes $M$, since
$[p,q]=\ad w$ and $qM\subseteq M$. The centralizer of $M$ is stable, so it is $K$ and $M\subseteq Z$, which is false.

Hence $A=\Hom(V,Z)/W$ embeds in $Q/P$. Every nonzero submodule of $A$ contains $c$.

\emph{(ii) $l\ge z$.} If $W\subseteq\Hom(V,\m Z)$, then $\Hom(V,\m Z)/W$ does not contain $c$. So it is zero and $l=u(z-1)\ge z$. Otherwise $W$ is strictly larger than $\phi\otimes\m Z$.

Let $I=\operatorname{Ann}_SA$. Since the common kernel of $Q/P$ is a line, $(Q/P)^*$ is cyclic, and $A^*\cong S/I$. Dualizing, we see that
\begin{equation}\label{eq:kerI}
 \text{the elements of $Q/P$ killed by $I$ are exactly those of $A$.}
\end{equation}

\emph{(iii)} Let $a_i=\dim\m^iV/\m^{i+1}V$. For $j\ge0$ let $Z[j]$ be the set of elements of $Z$ killed by $\m^j$, and $b_j=\dim Z[j+1]/Z[j]$. Then for every $m\ge0$
\begin{equation}\label{eq:assign}
 l\ \ge\ \sum_{i+j\le m}a_ib_j-\binom{m+1}2 .
\end{equation}
Choose bases of $V$ and $Z$ adapted to the two filtrations. Consider a map that sends one basis vector of degree $i$ to an element of $Z[j+1]$ and kills the other basis vectors. If we apply $i+j$ elements of $\m$ to it,
only the terms with $i$ precompositions can be nonzero, and these lie in $\phi\otimes Z[1]$. Since $Z$ is cyclic and $z\ge2$, $Z[1]\subseteq\m Z$, and we get zero in $A$.
So the maps with $i+j\le m$ give elements of $A$ killed by $\m^m$. As $A^*$ is cyclic, these form a space of dimension at most $\dim S/\m^m=\binom{m+1}2$.

\emph{(iv) We have}
\begin{equation}\label{eq:I2}
 I\subseteq\m^2,\qquad\text{except possibly if } z=3,\ l=5,\ k=4,\ u=3,\ t=1,\ d=0.
\end{equation}
Otherwise a general linear form $s$ acts on $A^*$ by a single block. Its power $s^{u+z-2}$ maps $\Hom(V,Z)$ to $\phi\otimes\m Z$, since the only possibly nonzero term is $s^{z-1}fs^{u-1}$. So $\dim A\le u+z-2$ and $l\ge(u-1)(z-1)+1$.
As $l\le10-z$ and $u\ge3$, this gives $z=3$ and $u\le4$. If $K$ has class three, then $\gamma_3K\subseteq Z$ and $M\subseteq Z_2$, and \eqref{eq:wedge} gives $l\le d+\binom{u-d}2\le\binom u2$, which is less than $2u-1$ for $u=3,4$. So $\bar K$ is not abelian and $k\ge4$.
Hence $2u-1\le l\le5$, $u=3$, $l=5$ and $k=4$. Since $\dim Z(\bar K)\ge2$ we get $t=1$, and $\dim V/D=3$ gives $d=0$.

\subsection*{Lower bounds for $l$}
The module $V$ is either a single Jordan block for some linear form, or $\dim\m V/\m^2V=2$. We say that it has \emph{one} or \emph{two directions}. The same applies to $Z$.
From \eqref{eq:assign} we get the following bounds.
\begin{itemize}
\item[(a)] $z=4$, $Z$ has two directions: $(b_j)=(b_0,3-b_0,1)$ with $b_0\ge1$. If $V$ has one direction, $l\ge4+b_0$ ($m=2$), and $l\ge5+b_0$ if $u\ge4$ ($m=3$). If $V$ has two, $l\ge7$ ($m=2$).
\item[(b)] $z=3$, $Z$ has two directions: $(b_j)=(2,1)$. If $V$ has one direction, $l\ge5$ ($m=2$). If $V$ has two, $l\ge6$ ($m=1$), and $l\ge8$ if $u\ge4$ ($m=2$).
\item[(c)] $z=3$, $Z$ has one direction, $V$ has two: $(b_j)=(1,1,1)$. Then $l\ge4+a_2$ ($m=2$), and $l\ge6$ if $u\ge5$ ($m=3$).
\item[(d)] $z=4$, $Z$ has one direction, $V$ has two: $l\ge5$. For $u=3$ this needs more than \eqref{eq:assign}. Let $\psi,\theta$ be the forms on $V/\m^2V$ with $\psi(\bar w)=\theta(\bar w)=0$ that are dual to $p\bar w,q\bar w$, and let $z_3$ span $Z[1]$. The actions of $p,q$ send $\psi\otimes z_3$ and $\theta\otimes z_3$ into $\phi\otimes\C z_3\subseteq W$.
So their classes lie in $\C c$, and $W$ contains $\psi\otimes z_3-\kappa c$, $\theta\otimes z_3-\kappa'c$ and $\phi\otimes\m Z$.
\end{itemize}

Now let both have one direction. Some line in $\langle p,q\rangle$ acts on $V$ by polynomials without linear term in the single block, and some line does so on $Z$. If the two lines are equal we call the actions \emph{aligned}, otherwise \emph{transverse}.
We choose $p$ to be a single block on $Z$ and $q=g(p)$ on $Z$ with $g$ of order at least two. In the aligned case we can take $p$ to be a single block on $V$ and $q=f(p)$ on $V$. In the transverse case we can take $q$ to be a single block on $V$ and $p=f(q)$ on $V$. In both cases $f$ has order at least two.
Let $z_j$ and $v_i$ be the bases of $Z$ and $V$ obtained by applying the powers of the single block to $z_0$ and $v_0=\bar w$. Identify
\[
 \Hom(Z,V)=\Lambda=\C[X,Y]/(X^u,Y^z),
\]
where $X^iY^j$ sends $z_{z-1-j}$ to $v_i$ and kills the other $z_m$. Let $A^\vee\subseteq\Lambda$ be the orthogonal space of $W$ for the trace pairing. Then $\dim A^\vee=uz-l$, and $A^\vee$ is isomorphic to $A^*$ with signs changed. So it is cyclic, and every element that does not vanish on $c$ generates it.
Choose such a generator $G$. Since $\phi\otimes\m Z\subseteq W$, we can normalize it so that $G(0,Y)=Y^{z-1}$. Let $\alpha X$ be the linear part of $G$.
\begin{itemize}
\item[(e)] \emph{Aligned.} Here $p$ and $q$ act on $\Lambda$ by $X-Y$ and $f(X)-g(Y)$. Modulo terms of degree at least three, $A^\vee$ is spanned by $G$ and $pG$. So $l\ge6-2=4$. If $u\ge4$ or $z\ge4$, the same count with $G,pG,p^2G,qG$ modulo degree four gives $l\ge9-4=5$.
If $\alpha=0$, these bounds improve to $6-1=5$ and $9-2=7$.
\item[(f)] \emph{Transverse.} Here $p$ and $q$ act by $f(X)-Y$ and $X-g(Y)$. They generate the maximal ideal of $\Lambda$, so $A^\vee$ is the ideal $(G)$. If $\alpha=0$, then $l\ge6-1=5$, and $l\ge9-3=6$ if $u\ge4$ or $z\ge4$. If $\alpha\ne0$, then $G=Y^{z-1}+XU$ with a unit $U$.
Modulo $G$, $X=-Y^{z-1}U^{-1}$ is a multiple $\lambda Y^{z-1}$, $\lambda\ne0$, because $Y^{z-1}X$ and $Y^z$ vanish. So $(X-\lambda Y^{z-1})\subseteq(G)$. The first ideal has codimension $z$, and $(G)$ has codimension $l\ge z$ by (ii). So they are equal and $l=z$.
\end{itemize}

\emph{(v) Let $z=3$, let the actions be aligned with $\alpha\ne0$, and let $I\subseteq\m^2$. Then $I\subseteq\operatorname{Ann}_SZ$.} After changing signs, $I$ annihilates $G$. Among the monomials of degree at least two in $p,q$ only $p^2$ gives a term of degree three in $p^iq^jG$, namely $\alpha(X-Y)^2X\ne0$.
So no element of $I$ contains $p^2$. All other monomials kill $Z$, where $p^3=0$ and $q\in\C p^2$.

\subsection*{Symmetric forms}
Let $C=C_K(M)$, $\bar C=C/M\subseteq V$, and $E=(Z_3\cap C)/Z_2$. So $M\subseteq C$, $D\subseteq\bar C\ne V$. For $a\in Z_3\cap C$ put $\beta_a(v,r)=[[a,v],r]$. This gives an injective map of $S$-modules
\[
 E\longrightarrow\operatorname{Sym}^2(V^*)\otimes Z,\qquad a\longmapsto\beta_a .
\]
Here $\beta_a$ is symmetric because $[a,[v,r]]=0$, and its rows $\beta_a(v,\cdot)$ are the elements $[a,v]$ of $W$. We say that $\beta_a$ is \emph{realized} by $a$. If $K$ has class three, $E=\bar C/D$. If $K$ has class four, $E$ contains $[\bar K,\bar K]=M/(M\cap Z_2)$ and
$E/[\bar K,\bar K]$ embeds in $\bar C/D$.

For $s\in\m Z$ let $b_s\in Z_2$ represent $\phi\otimes s\in W$. Then $J_s=\phi\otimes b_s$, which kills $M$, is a derivation of $K$. Its class modulo $\C c$ depends only on $s$, and $s\mapsto J_s$ is $S$-linear modulo $\C c$. \emph{If $J_s$ lies in $A$ modulo $P$, then $\phi^2s$ is realized}: by (i) we have $J_s=f+\ad a$ with $f\in\Hom(V,Z)$, and then $a\in Z_3\cap C$ and $\beta_a=\phi^2s$.

\emph{(vi) If $I\subseteq\m^2$, then $\phi^2s$ is realized for all $s\in Z[1]$,} because $\m^2J_s=0$ and \eqref{eq:kerI} applies.

\emph{(vii) If $\dim\bar C>d$, then $I\subseteq\operatorname{Ann}_SZ$.} The elements of $R$ vanish on $\bar C$. So the image of $W$ in $\Hom(\bar C,Z)$ has dimension at most $d$, and it contains $I\Hom(\bar C,Z)$. But if $\rho\in S$ is not zero on $Z$, its rank on $\Hom(\bar C,Z)$ is at least $\dim\bar C$, as one sees from a flag of submodules in $\bar C$.

\emph{(viii) Let $I\subseteq\m^2\cap\operatorname{Ann}_SZ$. Then $\phi^2s$ is realized for all $s\in\m^2Z$, and for all $s\in\m Z$ if $Z$ has one direction.} For $s\in\m Z$ we have $IJ_s\subseteq\C c$, so $I\m J_s=0$. If $Z$ has one direction, then
$I\subseteq(q-g(p),p^z)\cap\m^2=\m(q-g(p))+(p^z)$. Both $q-g(p)$ and $p^{z-1}$ map $J_s$ to $\C c$. So $IJ_s=0$.

\emph{(ix) Let $z=3$, let $Z$ have one direction, and let $V$ have two directions or the actions be aligned.} Choose $p$ and $q=g_2p^2$ on $Z$ as above. In the case of two directions choose any such $p,q$. There is a linear form $\psi$ on $V$ with $\psi(\bar w)=0$, $\psi p=\phi$ and $\psi q=0$. Then
\begin{equation}\label{eq:W0}
 b_1=\phi\otimes z_1,\qquad b_2=\phi\otimes z_2,\qquad h=\psi\otimes z_2\qquad\text{lie in }W .
\end{equation}
Only $h$ needs a proof. The map $b_1+h$ commutes with $p$ and $q$. So its class is in $\C c$, and there is $v\in Z_2$ with $[v,\cdot\,]=b_1+h-\kappa c$. Suppose $\kappa\ne0$. Then $pv,p^2v$ represent $-\kappa\phi\otimes z_1,-\kappa\phi\otimes z_2$. On the span of $v,pv,p^2v$ modulo $Z$, $p$ and $q$ have the same matrices as on $Z$.
On the sum of this span and $Z$, the upper right block of $[p,q]$ is therefore a sum of two commutators of $3\times3$ matrices and has trace zero. But $[p,q]=\ad w$ sends $v,pv,p^2v$ to $\kappa z_0-z_1,\kappa z_1,\kappa z_2$, and the trace is $3\kappa$. So $\kappa=0$.

\emph{(x) In the situation of (ix) let $I\subseteq\m^2\cap\operatorname{Ann}_SZ$. Then}
\begin{equation}\label{eq:three}
 \phi^2z_2,\qquad\phi^2z_1,\qquad 2\phi^2z_1+(\phi\otimes\psi+\psi\otimes\phi)z_2
\end{equation}
\emph{are realized, and $\dim E\ge3$.} By (viii) only the third form is left. Let $b',b\in Z_2$ represent $2b_1+h$ and $b_2$. Then $J=\phi\otimes b'+\psi\otimes b$ is a derivation that kills $M$, because the form is symmetric. We have
\[
 [p,J]=\phi\otimes(pb'-b)+\psi\otimes pb,\qquad[q,J]=\phi\otimes qb'+\psi\otimes qb,
\]
and $pb'-b,\,pb,\,qb',\,qb\in Z$. From $p(qb)-q(pb)=[w,b]=-z_2$ we get $qb\in\m Z$. Applying $p$ twice more to $[p,J]$ gives an element of $\phi\otimes\m Z+\psi\otimes\C z_2\subseteq W$. The $\psi$-part of $(q-g_2p^2)J$ is $\psi\otimes(qb-g_2p^2b)$ with $qb-g_2p^2b\in\m Z$, and its $\phi$-part has values in $Z$. So $p$ and $q$ map it
into $\phi\otimes\m Z+\psi\otimes\C z_2$. Thus $p^3$ and $\m(q-g_2p^2)$ kill $J$ modulo $W$, and so does $I$. By \eqref{eq:kerI} and (i), $J=f+\ad a$ as before, and $a$ realizes the form.

The first and third forms in \eqref{eq:three} are killed by $p$ and $q$.

\subsection*{$K$ has class three}
Then $t=0$, $E=\bar C/D$, $M\subseteq Z_2$ and $\gamma_3K\subseteq Z$. By \eqref{eq:I2} and (vi), $E\ne0$. So (vii) applies and $I\subseteq\m^2\cap\operatorname{Ann}_SZ$. Since $\bar C\ne V$, $\dim E\le k-1$. From $l\ge z$ and $k\ge2$ we get $z\le5$.
We use two remarks. If $Z$ has one direction, \emph{the transverse case is impossible}: by (viii), $\bar C/D$ contains a copy of $\m Z$, hence one of $\langle z_{z-2},z_{z-1}\rangle$, on which $q=0$ and $p\ne0$; but $p=f(q)$ on $V$. And \emph{if $V$ has one direction, the common kernel of $\bar C/D$ has dimension at most one.}

\emph{$z=5$.} Then $k=2$ and $\dim E\le1$. But $\dim\m^2Z\ge2$, contrary to (viii).

\emph{$z=4$, one direction.} Then $\dim E\ge3$, so $k\ge4$ and $l=4$. This contradicts (d) or (e), and the transverse case is impossible.

\emph{$z=4$, two directions.} As $l\le6$, (a) shows that $V$ has one direction, $l\ge5$ and $k\le3$. By \eqref{eq:wedge}, $l-d\le\binom k2$. So $(k,l)=(3,5)$ with $d\ge2$, or $k=2$ with $d\ge l-1\ge4$. In both cases $u=k+d\ge5$, so $l\ge6$ by (a). So $l=6$, $k=2$ and $\dim R\le1$.
If $a$ realizes $\phi^2s$ with $0\ne s\in\m^2Z$, then $[a,w]\in M$ represents $\phi\otimes s$. So $R=\phi\otimes\m^2Z$. Hence $\phi\otimes\m Z$ maps onto a plane in $D\subseteq V$ that is killed by $\m$, a contradiction.

\emph{$z=3$.} By (vi) and (viii), $\dim E\ge2$, so $k\ge3$ and $l\le6$. Suppose $Z$ has two directions. Then the forms $\phi^2s$ with $s\in\m Z$ give a plane in $\bar C/D$ killed by $\m$. So $V$ has two directions. By (b), $l=6$ and $u=3$. Hence $k=3$, $d=0$, and \eqref{eq:wedge} gives $l\le3$, a contradiction.
So $Z$ has one direction and (x) applies. The common kernel of $\bar C/D$ has dimension at least two, so $V$ has two directions. Also $k-1\ge\dim E\ge3$, so $l\le5$. By (c), $u\le4$. So $u=k=4$, $d=0$, $a_2=1$ and $l=5$. Now $\dim\bar C=3$ and $W=R$ vanishes on $\bar C$. So $l\le\dim\Hom(V/\bar C,Z)=3$, a contradiction.

\subsection*{Class at least four: the cases}
Now $k\ge4$, so $z\le4$, and $k\le6$. By the remark after \eqref{eq:wedge}, either $K$ has class four, or $K$ has class five, $z=l=3$, $k=6$ and the layers of $\bar K$ have dimensions $3,2,1$. The possible $(z,l)$ are $(4,4)$ with $k=4$; $(3,3)$ with $k\le6$; $(3,4)$ with $k\le5$; and $(3,5)$ with $k=4$.

\subsection*{The case $l=z$}
By (a)--(f) the actions are transverse and $A^\vee=(X-\lambda Y^{z-1})$ with $\lambda\ne0$. Let $\psi$ be the form dual to $v_1$ in the basis $(v_i)$. Then $W$ has the basis
\[
 b_0=\phi\otimes z_0+\lambda\,\psi\otimes z_{z-1},\qquad b_j=\phi\otimes z_j\quad(1\le j<z).
\]
Let $J$ be the shift $b_j\mapsto b_{j+1}$, and also $z_j\mapsto z_{j+1}$. On $W$, $p=J$ and $q=g(J)-\lambda J^{z-1}$. So $q^2W=0$. Every element of $W$ maps $\m V$ to $\m Z$.

\emph{A special element.} Choose $a\in M\setminus Z_2$ whose image in $\bar K$ is central and killed by $p$ and $q$. In class five take a generator of $\gamma_3\bar K$. Then $a\in Z_3\cap C$ and $pa,qa\in M\cap Z_2$. So $v\mapsto[a,v]$ is a homomorphism $V\to W$ of $S$-modules. On its image $p=f(q)=0$. So the image is $\C b_{z-1}$,
and by symmetry we can scale $a$ so that $\beta_a=\phi^2z_{z-1}$.

\emph{Claim: $pa$ has a nonzero $b_0$-coefficient in $W$.} In a basis of $Z_2$ that consists of the $z_j$ and of lifts of the $b_j$ we have
\[
 p=\begin{pmatrix}J&U\\0&J\end{pmatrix},\qquad q=\begin{pmatrix}g(J)&*\\0&g(J)-\lambda J^{z-1}\end{pmatrix},
\]
and the upper right block of $[p,q]=\ad w$ is $-1$. Taking traces we get $z=\lambda\operatorname{tr}(UJ^{z-1})$. So $p$ maps a lift of $b_{z-1}$ to an element of $Z$ with nonzero $z_0$-coefficient. In particular $p[a,w]$ modulo $Z$ is zero, and $p[a,w]\in Z$ has a nonzero $z_0$-coefficient. For $i\ge1$ we have $[a,q^iw]\in Z$. So for $i\ge2$
\[
 [a,q^iw]=q[a,q^{i-1}w]-[qa,q^{i-1}w]\in\m Z .
\]
Since $pw\in f(q)w+M$ and $M$ is abelian, $[a,pw]\in\m Z$. So $[pa,w]=p[a,w]-[a,pw]$ has a nonzero $z_0$-coefficient, which proves the claim.
As $R$ is stable under $p$ and contains $pa$, we get $R=W$ and $d=0$.

\emph{Class four.} A symmetric form with rows in $W$ is determined by its first row. So these forms have the basis $\phi^2z_0+\lambda(\phi\otimes\psi+\psi\otimes\phi)z_{z-1}$, $\phi^2z_j$ for $1\le j<z$. On them $p=J$ and $q=g(J)-2\lambda J^{z-1}$. So $[\bar K,\bar K]$ corresponds to the last $t$ basis vectors, and
\[
 (\gamma_3K+Z)/Z=\langle b_{z-t},\dots,b_{z-1}\rangle .
\]
Hence $\bar M=M/(\gamma_3K+Z)$ has dimension $(t+l)-t=z$. By \eqref{eq:wedge} it is a quotient of $\bigwedge^2V$, and $u=k-t$.

If $z=4$ then $k=4$, $t=1$, $u=3$ and $\dim\bigwedge^2V=3$, a contradiction. So $z=3$. If $t=3$ then $k=6$, $u=3$ and $\bigwedge^2V\cong[\bar K,\bar K]$. On $\bigwedge^2V$ the rank of $q$ is two, but on the forms above it is at most one, a contradiction.
So $t\le2$ and $3\le u\le5$. We claim that $p$ is a single block on $\bar M$. If $t=1$, $pa$ has a nonzero $b_0$-coefficient and $pb_0=b_1\notin\gamma_3K+Z$. If $t=2$, there is $a'\in M$ with $pa'\in a+Z_2$, and $p^2a'$ has a nonzero $b_0$-coefficient because $pW$ has none. This proves the claim.
On $\bar M$ the operators commute, so $q$ is a polynomial in $p$. It has no linear term: for $t=1$ we see this on $W/\langle b_2\rangle$, and for $t=2$ on $[\bar K,\bar K]$. So $q^2\bar M=0$.
On $\bigwedge^2V$, $p=f(q)$ raises the sum of the two indices in $v_i\wedge v_j$ by at least two. So $p^2\bigwedge^2V$ is contained in the span of the $v_i\wedge v_j$ with $i+j\ge5$. This span is contained in $q^2\bigwedge^2V$: for $u=5$,
\[
 q^2(v_0\wedge v_3)=v_2\wedge v_3+2v_1\wedge v_4,\qquad q^2(v_1\wedge v_2)=v_2\wedge v_3+v_1\wedge v_4,
\]
and $q$ maps $v_1\wedge v_4$ to $v_2\wedge v_4$ and this to $v_3\wedge v_4$. For $u<5$ we pass to a quotient. So $p^2\bar M\subseteq q^2\bar M=0$, a contradiction.

\emph{Class five.} Then $u=3$ and $p=f_2q^2$ on $V$. The space $M/(\gamma_3K+(M\cap Z_2))$ is a plane and a quotient of $\bigwedge^2V$, which is a single block of size three for $q$ and on which $p$ acts by $-f_2$ times the square of $q$. So $p$ and $q^2$ map $M$ to $\C a+(M\cap Z_2)$.
For $b\in M$ write $[b,v]\equiv\beta(v)a$ modulo $Z_2$, where $\beta$ is a linear form on $V$. Since $[[b,v],r]=[[b,r],v]$ and $\beta_a=\phi^2z_2$, $\beta(v)\phi(r)=\beta(r)\phi(v)$. So $\beta\in\C\phi$. Choose $b$ with $\beta\ne0$. As $qa\in Z_2$ and $\phi q=0$, $[qb,w]\in Z_2$.
By the claim, $p[b,w]$ has a nonzero $b_0$-coefficient modulo $Z$. On the other hand $[pb,w]$ and $[q^2b,w]$ lie in $\C b_2$ modulo $Z$. Since $qW\subseteq\C b_2$, so does
\[
 [b,q^2w]=q^2[b,w]-2q[qb,w]+[q^2b,w].
\]
As $pw\in f_2q^2w+M$, $p[b,w]=[pb,w]+[b,pw]$ lies in $\C b_2$ modulo $Z$, a contradiction.

\subsection*{The case $z=3$, $l=4$}
Here $K$ has class four and $k\le5$. By (b), (c), (e), (f), $Z$ has one direction, $u=3$, and $V$ has two directions or the actions are aligned. Here $\bar K$ is not abelian, so $\dim V/D\ge3$ by the statement on layers. Since $\dim V/D=k-t$ and $u=3$, we get $d=0$, $W=R$ and $t=k-3\le2$. By \eqref{eq:wedge} and $\dim M/Z=t+4$,
\begin{equation}\label{eq:g3}
 \dim(\gamma_3K+Z)/Z\ge t+1\ge2 .
\end{equation}

\emph{$V$ has two directions.} The only line in $\bigwedge^2V$ killed by $p$ and $q$ is spanned by $p\bar w\wedge q\bar w$, and it contains the images of $p$ and $q$. So $p$ and $q$ kill every proper quotient of $\bigwedge^2V$, in particular $[\bar K,\bar K]$. Hence for $a\in M$ we have $pa,qa\in M\cap Z_2$, the map $v\mapsto[a,v]$, $V\to W$, is $S$-linear, and
$[a,w]=q(pa)-p(qa)\in\m W$. Let $\theta$ be the form dual to $q\bar w$. As in (d), $W$ is spanned by $b_1,b_2,h$ and $\theta\otimes z_2-\kappa c$. So $\m W\subseteq\langle b_1,b_2\rangle$. Write $[a,w]=\mu b_1+\nu b_2$ in $W$. Then $[a,pw]=\mu b_2$. So $\beta_a(\bar w,p\bar w)=0$ and $\beta_a(p\bar w,\bar w)=\mu z_2$.
By symmetry $\mu=0$. So $[M,K]\subseteq\C b_2$ modulo $Z$, contrary to \eqref{eq:g3}.

\emph{The actions are aligned.} By (e), $\alpha\ne0$. Modulo degree three $A^\vee$ is spanned by $G$ and $pG$, and the leading term of $pG$ is $\alpha(X^2-XY)$. So $X^2\notin A^\vee$, and some element of $W=R$ does not vanish on $v_2$. But $R$ vanishes on $\bar C$, and every nonzero submodule of $V$ contains $v_2$. So $\bar C=0$ and $E=[\bar K,\bar K]$ has dimension $t\le2$.
By \eqref{eq:I2} and (v), (x) applies, and $\dim E\ge3$, a contradiction.

\subsection*{The case $z=3$, $l=5$}
Here $n=14$, $k=4$, $t=1$, $u=3+d$, $\dim M/Z=6-d$, and $K$ has class four. Let $a\in M$ generate $[\bar K,\bar K]$ modulo $Z_2$. Then $pa,qa\in M\cap Z_2$, and $v\mapsto[a,v]$ is an $S$-linear map $V\to R$. Let $r$ be its rank. Its image is $(\gamma_3K+Z)/Z$ and its kernel contains $\bar C\supseteq D$. So by \eqref{eq:wedge}
\begin{equation}\label{eq:rank}
 \max(1,3-d)\le r\le3,\qquad \dim E\le1+\dim\bar C/D\le4-r .
\end{equation}

\emph{$r\le2$ and $\dim\bar C=d$.} Then $d\ge1$, so $I\subseteq\m^2$ by \eqref{eq:I2}. As $\dim E=1$, (vi) shows that $\dim Z[1]=1$, so $Z$ has one direction, and $\beta_a$ is a multiple of $\phi^2z_2$. So $r=1$, $d\ge2$ and $u\ge5$. By (c) and (f) the actions are aligned. By (e), $\alpha\ne0$. So (v) and (x) give $\dim E\ge3$, a contradiction.

\emph{$r\le2$, $\dim\bar C>d$, $Z$ has one direction.} Again $d\ge1$, and $I\subseteq\m^2\cap\operatorname{Ann}_SZ$ by (vii). As $u\ge4$ and $l=5$, (f) excludes the transverse case. By (x), $\dim E\ge3$. So $r=1$, $d\ge2$, $u\ge5$, and by (c) the actions are aligned. The image of $v\mapsto[a,v]$ is a line killed by $\m$, so the map kills $\m V$, and by symmetry $\beta_a\in\C\phi^2z_2$.
So the other two forms in \eqref{eq:three} span a plane killed by $\m$ in $E/[\bar K,\bar K]\subseteq\bar C/D$. This is impossible as $V$ has one direction.

\emph{$r\le2$, $Z$ has two directions.} By (b), $V$ has one direction. By (vi), all $\phi^2s$ with $s$ in the plane $\m Z$ are realized. The common kernel of $\bar C/D$ has dimension at most one. So some $\phi^2s\ne0$ is a multiple of $\beta_a$, and $r=1$, $d\ge2$, $u\ge5$. Let $A^\vee\subseteq\Hom(Z,V)$ be the orthogonal space of $W$ and $G$ a generator, as before. Since $\phi\otimes\m Z\subseteq W$, $G$ maps $\m Z$ to $\m V$. On $\m Z$
the operators $p,q$ are zero. So restriction to $\m Z$ maps $A^\vee$ onto the submodule of $\Hom(\m Z,\m V)$ generated by $G|_{\m Z}$, which has dimension at most $u-1$. The kernel has dimension at most $u$. So $l\ge3u-(2u-1)=u+1\ge6$, a contradiction.

\emph{$r=3$.} By \eqref{eq:rank}, $\dim E=1$, and $E$ is spanned by $\beta_a$, which has rank three. So no $\phi^2s$ with $s\ne0$ is realized. By (vi), $I\not\subseteq\m^2$, and \eqref{eq:I2} gives $u=3$ and $d=0$. Now $A^\vee$ has dimension $9-5=4$ and is a single block for a general linear form. So some product of three elements of $\m$ does not kill $G$. Recall that $G(\m Z)\subseteq\m V$.

If $V$ has two directions, then $\m^2V=0$. In a product of three elements applied to $G$ the terms with at least two elements acting on $V$ vanish. The term with one vanishes because $\m G(\m^2Z)\subseteq\m^2V$, and the term with none because $\m^3Z=0$. If $Z$ has two directions, then $\m^2Z=0$, and we only have to note that $\m^2G(\m Z)\subseteq\m^3V=0$. So both have one direction.
If $\alpha=0$, the product has order at least five in $\Lambda=\C[X,Y]/(X^3,Y^3)$, so it vanishes. So $\alpha\ne0$, and by (f) the actions are aligned. Then $p^3G=3\alpha X^2Y^2\ne0$. So $p$ is a single block on $A^\vee$ and $qG$ is a combination of the $p^iG$. Since $qG$ has order at least three, $qG=\mu p^2G+\nu p^3G$. With $f=f_2X^2$ and $g=g_2Y^2$, the terms of degree three give
\[
 -g_2XY^2=\mu(-2X^2Y+XY^2).
\]
So $\mu=g_2=0$, and $qZ=0$. If $\beta_a(v_0,v_2)=0$, applying $p$ gives $\beta_a(v_1,v_2)=\beta_a(v_2,v_2)=0$ and $r\le2$. So $\beta_a(v_0,v_2)\ne0$. From $0=q\,\beta_a(v_0,v_0)=2f_2\beta_a(v_0,v_2)$ we get $f_2=0$. So $q$ is zero on $V$, on $Z$, on $W$, and by \eqref{eq:wedge} on $M/(\gamma_3K+Z)$.
Hence $q(pa)\in Z$ and $qa\in\gamma_3K+Z$, so $[a,w]=q(pa)-p(qa)$ lies in $p(\gamma_3K)+Z$. But $[a,w]$ generates the nonzero module $(\gamma_3K+Z)/Z$, a contradiction. This proves Proposition~\ref{prop:center}.\qed

\section{Two directions}\label{sec:twodir}

From now on $n\le14$ and $e(\g)=1$. So $M$ is abelian and $\dim Z=2$. We choose the generators and a basis of $Z$ such that
\begin{equation}\label{eq:Z2}
 Z=\langle z_0,z_1\rangle,\qquad pz_0=z_1,\qquad pz_1=qz_0=qz_1=0 .
\end{equation}
Then $Z(\g)=\C z_1$, and $\dim H^1(\g,\g)=\dim\Der\g-(n-1)=2$.

\begin{proposition}\label{prop:twodir}
Some linear combination of $p$ and $q$ is a single Jordan block on $V$.
\end{proposition}

Suppose not. Then $\dim\m V/\m^2V=2$. Let $\phi,\psi,\theta$ be the forms on $V/\m^2V$ dual to $\bar w,p\bar w,q\bar w$. We use statement (i) of Section~\ref{sec:center}, whose proof does not use $\dim Z\ge3$, and Lemma~\ref{lem:c}:
a derivation of $K$ that kills $M$ and commutes with $p$ and $q$ modulo inner derivations is the sum of an inner derivation and a multiple of $\phi\otimes z_0$; and $\phi\otimes z_1$ is inner.

\subsection*{An abelian ideal}
For $b\in Z_2(K)$ we write $b\sim f$ if $[b,\cdot\,]=f\in\Hom(V,Z)$. The commutators of $\psi\otimes z_1$ and $\theta\otimes z_1$ with $p,q$ are multiples of $\phi\otimes z_1$. So there are $s\sim\kappa\phi\otimes z_0+\psi\otimes z_1$ and $s'\sim\kappa'\phi\otimes z_0+\theta\otimes z_1$ in $Z_2(K)$. Then $qs\in Z$ and $ps\sim(\kappa-1)\phi\otimes z_1$, and
$p^2s\in Z$. Apply $[p,q]=\ad w$ to $ps$ and to $s$. This gives $pqps=(1-\kappa)z_1$ and $qps\equiv\kappa z_0$ modulo $z_1$. So $\kappa=\frac12$. If we replace $p$ by $p+\lambda q$, then \eqref{eq:Z2} and $\psi$ do not change and $\theta$ becomes $\theta-\lambda\psi$. With $\lambda=2\kappa'$ we reach $\kappa'=0$. So there are
\[
 b_0\sim\phi\otimes z_1,\qquad b_p\sim\phi\otimes z_0+2\psi\otimes z_1,\qquad b_q\sim\theta\otimes z_1 .
\]
Modulo $Z$ we have $pb_p\equiv qb_q\equiv-b_0$, and $pb_q$, $qb_p$, $pb_0$, $qb_0$ are zero. Applying $[p,q]$ to $b_0$ and $b_q$ gives $qb_0\equiv-z_0$ modulo $z_1$ and $pb_0\in\C z_1$. Changing $b_0$ by a multiple of $z_0$ we get $pb_0=0$.

The map $L=\phi\otimes b_0-\theta\otimes z_0$, which kills $M$, is a derivation of $K$, since $[L(a),b]=\phi(a)\phi(b)z_1$ is symmetric. We have $[p,L]=-\theta\otimes z_1$ and $[q,L]\in\C\phi\otimes z_1$. So there are $\tau\in\C$ and $v\in C_K(M)$ with
\[
 \ad(v)|_K=\phi\otimes(b_0+\tau z_0)-\theta\otimes z_0 .
\]
Applying this to $w$ gives $b_0\in M$. Taking commutators with $p$ and $q$ gives $pv\in-b_q+\C b_0+Z$ and $qv\in\C b_0+Z$.

The images of $b_p,b_q,v$ in $V$ lie in $\m^2V$. Indeed $\phi$ vanishes on them, because they centralize $M$ and an element outside $H$ generates $K$. Now $[b_p,v]=2\psi(v)z_1$ and $[v,b_p]=-\theta(b_p)z_0$, so $\psi(v)=\theta(b_p)=0$. Next $[b_q,v]=\theta(v)z_1$ and $[v,b_q]=-\theta(b_q)z_0$, so $\theta(v)=\theta(b_q)=0$.
Finally $0=[b_p,b_p]=2\psi(b_p)z_1$ and $2\psi(b_q)z_1=[b_p,b_q]=-\theta(b_p)z_1=0$. We see also that $b_p,b_q,v$ commute. So $M+\langle b_p,b_q,v\rangle$ is an abelian ideal of $\g$. Its dimension is at least six, since $b_0,b_p,b_q,v$ are independent modulo $Z$.

Let $\mathfrak a\subseteq K$ be a maximal abelian ideal of $\g$ that contains it. By Engel's theorem $C_K(\mathfrak a)=\mathfrak a$. Moreover $C_\g(\mathfrak a)=\mathfrak a$: an element outside $K$ that centralizes $\mathfrak a$ could be taken as a generator, and then $w$ and hence $K$ would centralize $\mathfrak a\ni b_0$.
As $\mathfrak a$ commutes with $b_p$ and $b_q$, its image in $V$ lies in $\m^2V$. Put
\[
 \mathfrak h=\g/\mathfrak a,\qquad V'=K/\mathfrak a=[\mathfrak h,\mathfrak h],\qquad s=\dim V' .
\]
So $V'$ is abelian, $\dim\m V'/\m^2V'=2$, $s\ge3$, and $6\le\dim\mathfrak a=n-2-s$. A cocycle $\mathfrak h\to\mathfrak a$ defines a derivation of $\g$ that kills $\mathfrak a$. If it is inner, it comes from an element of $C_\g(\mathfrak a)=\mathfrak a$. Hence
\begin{equation}\label{eq:H1a}
 \dim H^1(\mathfrak h,\mathfrak a)\le2 .
\end{equation}

\subsection*{Weights}
Let $N=\mathfrak a^*$ with the dual action of $\mathfrak h$. Since $N/\mathfrak hN$ is dual to $Z(\g)$, $N$ is generated by one element $d$. Since $N/V'N$ is dual to $Z$, \eqref{eq:Z2} shows that it has the basis $d,xd$, and $yd,x^2d\in V'N$. Filter $\mathfrak h$ by its lower central series and $N$ by $N_{\ge i}$, the span of the products of at least $i$ elements $x,y$ applied to $d$. Let
$\mathcal H=\bigoplus\mathcal H_i$ and $\mathcal N=\bigoplus\mathcal N_i$ be the associated graded objects. Let $X,Y$ be the images of $x,y$, and
\[
 T=[X,Y],\qquad P=[X,T],\qquad Q=[Y,T].
\]
These span $\mathcal H_1,\mathcal H_2,\mathcal H_3$ and are independent. Put $\delta=\dim\mathcal H_4$. So $\delta>0$ if $s>3$. In $\mathcal N$ we have $Yd=0$ and $X^2d\in\C Td$. As $YXd=-Td$, we can replace $x$ by $x+\mu y$ and get $X^2d=0$. (We do not use \eqref{eq:Z2} any more.) Since $\dim N\ge6$, $\mathcal N_0,\mathcal N_1,\mathcal N_2$ are the lines
spanned by $d,Xd,Td$, and $\mathcal N_3$ is spanned by $XTd$ and $YTd$.

We regard $i$-cochains of $\mathfrak h$ with values in $\mathfrak a=N^*$ as functions of $i$ elements of $\mathfrak h$ and one element of $N$. The \emph{weight} of an input is the sum of the weights of these $i+1$ elements. Brackets and actions do not lower weights. So the cochains that vanish on all inputs of weight greater than $D$ form a subcomplex $C_{\le D}$,
and its graded pieces are the weight components of the complex $C(\mathcal H,\mathcal N^*)$, with cohomology $H^i(\mathcal H,\mathcal N^*)_j$. We use two consequences.

\emph{(1)} $H^1(C_{\le D})\to H^1(\mathfrak h,\mathfrak a)$ is injective: the coboundary of a $0$-cochain whose top weight is $i>0$ has a nonzero component of weight $i$, because $\mathcal N_i=X\mathcal N_{i-1}+Y\mathcal N_{i-1}$. \emph{The rank of a filtered map is at least the sum of the ranks of its graded pieces.} So if $c^i_j$ is the
dimension of the weight $j$ part of $C^i(\mathcal H,\mathcal N^*)$ and $\rho_j$ is the rank of the differential on $C^2(\mathcal H,\mathcal N^*)_j$,
\begin{equation}\label{eq:H1count}
 \dim H^1(\mathfrak h,\mathfrak a)\ \ge\ \sum_{j=1}^D(c^1_j-c^2_j+\rho_j-\dim\mathcal N_j).
\end{equation}

\emph{(2)} If $H^2(\mathcal H,\mathcal N^*)_j=0$ for all $j$ with $D'<j\le D$, every $2$-cocycle in $C_{\le D}$ is cohomologous to one in $C_{\le D'}$. We see this by removing the component of highest weight repeatedly.

The dimensions are $(c^1_1,c^1_2,c^1_3)=(2,3,5)$ and $(c^2_1,c^2_2,c^2_3)=(0,1,3)$. So \eqref{eq:H1count} with $D=3$ gives at least $4-\dim\mathcal N_3$, and $\dim\mathcal N_3=2$ by \eqref{eq:H1a}. Then $c^1_4=7+\delta$, $c^2_4=7$, and $\rho_4=1$: the only triple of weight four is $X,Y,T$ with the test vector $d$, and the term with $[X,T]$ shows that the differential is not zero there.
So \eqref{eq:H1count} with $D=4$ gives $\dim\mathcal N_4\ge1+\delta$. Hence $\dim\mathfrak a\ge6+\delta$.

If $s=6$, then $\dim\mathfrak a\le6$ and $\delta\ge1$, a contradiction. If $s=5$, then $\dim\mathfrak a\le7$. So $\delta=1$ and $N_{\ge5}=0$. The first four layers of $\mathfrak h$ have total dimension $6<\dim\mathfrak h=7$. So $\gamma_5\mathfrak h\ne0$. But it acts on $N$ by products of at least five generators, so by zero. This contradicts $C_\g(\mathfrak a)=\mathfrak a$. Therefore $s=3$, or $s=4$ and $\dim\mathfrak a\in\{7,8\}$.

\subsection*{The graded modules}
For $s=4$ let $R$ span $\mathcal H_4$ and write
\[
 [X,P]=aR,\qquad[X,Q]=[Y,P]=bR,\qquad[Y,Q]=cR,\qquad(a,b,c)\ne0 .
\]
For $s=3$ put $R=0$. The following vectors span $\mathcal N_0,\dots,\mathcal N_4$:
\[
 d,\quad d_1=Xd,\quad d_2=Td,\quad d_3=Pd,\quad d_3'=Qd,\quad d_4=T^2d,\quad d_4'=Rd .
\]
The action of $X$ and $Y$ is given by
\[
 Xd_1=0,\quad Xd_2=\tfrac12d_3,\quad Xd_3=\tfrac23a\,d_4',\quad Xd_3'=d_4+\tfrac12b\,d_4',
\]
\[
 Yd_1=-d_2,\quad Yd_2=d_3',\quad Yd_3=b\,d_4',\quad Yd_3'=c\,d_4' .
\]
Indeed $[X^2,Y]d=0$ gives $Td_1=-Xd_2$, and $d_3=Xd_2-Td_1$. So $Xd_2=\frac12d_3$ and $Td_1=-\frac12d_3$. Next $Pd_1=XTd_1-TXd_1=-\frac12Xd_3$, and $Xd_3=[X,P]d+Pd_1=a\,d_4'-\frac12Xd_3$. Also $Qd_1=YTd_1-TYd_1=-\frac12bd_4'+d_4$, and $Xd_3'=[X,Q]d+Qd_1$. The other equations are clear.
By the lower bound for $\dim\mathcal N_4$ the seven vectors (six if $s=3$) are independent.

If $s=3$ then $\mathcal N_5=0$: $Xd_4=XQd_1=QXd_1=0$, $Yd_4=YQd_1=QYd_1=-Qd_2$, and $Yd_4=YTd_2=Qd_2+Td_3'=2Qd_2$. So $\dim\mathfrak a=6$. If $s=4$, then $\dim\mathcal N_5=\dim\mathfrak a-7\le1$.

The following facts are linear algebra over $\Q[a,b,c]$. They are verified by the program described in Section~\ref{sec:comp}, which exhibits minors that do not vanish at any of the parameter values in question.
\begin{itemize}
\item[(A)] In all cases $H^2(\mathcal H,\mathcal N^*)_j=0$ for $j\le4$.
\item[(B)] If $s=3$, or if $s=4$, $\mathcal N_5=0$ and $a\ne0$, then $H^2(\mathcal H,\mathcal N^*)_j=0$ for $j\ge9$.
\item[(C)] Let $s=4$. The differential on $C^1(\mathcal H,\mathcal N^*)_5$, restricted to cochains that involve only $\mathcal N_0,\dots,\mathcal N_4$, is injective if $a\ne0$. If $a=0$ its kernel is the line spanned by the cochain with the values
\[
\begin{array}{c|ccccccccc}
\text{input}&X,d_4&X,d_4'&Y,d_4&Y,d_4'&T,d_3&T,d_3'&P,d_2&Q,d_2&R,d_1\\ \hline
&\frac32b&1&\frac23c&0&b&\frac13c&b&\frac13c&1
\end{array}
\]
\item[(D)] Let $s=4$, $a=0$ and $\mathcal N_5=\C m$, where the elements of $\mathcal H$ act from $\mathcal N_{\le4}$ to $\mathcal N_5$ by $m$ times the values in (C). If $(b,c)\ne(0,0)$, then $H^2(\mathcal H,\mathcal N^*)_j=0$ for $j\ge10$.
\end{itemize}

\emph{If $s=4$ and $\mathcal N_5=0$, then $a\ne0$.} Suppose $a=0$, and lift the cochain in (C) to a cochain in $C_{\le5}$. Its coboundary is a cocycle in $C_{\le4}$. By (A) and (2) we can change the lift by an element of $C_{\le4}$ to a cocycle. Since $\mathcal N_5=0$, no coboundary has weight five. So its class is not in the image of $H^1(C_{\le4})$, which has dimension at least
two by \eqref{eq:H1count}. This contradicts \eqref{eq:H1a}.

\emph{If $s=4$ and $\mathcal N_5=\C m$, then we are in the situation of (D).} The $m$-coordinates of the actions $\mathcal H_i\times\mathcal N_{5-i}\to\mathcal N_5$ with $i\ge1$ form the coboundary of the $0$-cochain $m^*$. So they give an element of the kernel in (C). It is not zero because $\mathcal N_5=X\mathcal N_4+Y\mathcal N_4$. So $a=0$, and we can scale $m$.

\subsection*{The third derivation}
Let $\mathcal N_h$ be the last nonzero piece of $\mathcal N$. So $h=5$ in case (D), and $h=4$ otherwise. Let $\omega\in C^2(\mathfrak h,\mathfrak a)$ be the cocycle of the extension $\g$ for some linear section $\sigma\colon\mathfrak h\to\g$. By (B), (D) and (2) we can choose $\sigma$ such that $\omega\in C_{\le h+4}$. Let $\tilde m\in N_{\ge h}$ be a nonzero element, and if $h=4$ let it lift $d_4$.
Since $\mathfrak h\tilde m=0$, the map $j\colon N\to N$ with $j(d)=\tilde m$ and $j(\mathfrak hN)=0$ commutes with $\mathfrak h$. So does its transpose $j^*$ on $\mathfrak a$. The cocycle $j^*\omega$ vanishes unless the test vector involves $d$, and there it has the values of $\omega$ at $\tilde m$. So $j^*\omega\in C_{\le4}$. By (A) and (2) it is a coboundary, $j^*\omega(u,v)=u\eta(v)-v\eta(u)-\eta([u,v])$.
Then
\[
 \sigma(u)+a\longmapsto\eta(u)+j^*(a)\qquad(u\in\mathfrak h,\ a\in\mathfrak a)
\]
is a derivation of $\g$ with image in $\mathfrak a$. By \eqref{eq:inner} its restriction to $K$ is $\ad(z)|_K$ for some $z\in\g$. Since it is zero on $V'=K/\mathfrak a$, and $p,q$ act independently on $V'$, $z\in K$. So some $v\in V'$ acts on $N$ as $-j$, and $vd=-\tilde m$. But if $v\ne0$ has leading term in $\mathcal H_i$, $i\ge2$, then $vd$ has the corresponding
leading term in $\C d_2$, $\langle d_3,d_3'\rangle$ or $\C d_4'$, which is not zero. So $vd$ is not a nonzero multiple of $\tilde m$, and $v=0$ is impossible as well. This contradiction proves Proposition~\ref{prop:twodir}.\qed

\section{One direction: the transverse case}\label{sec:transverse}

Let $n\le14$ and $e(\g)=1$. By Proposition~\ref{prop:twodir} the image of $\langle p,q\rangle$ in $\Hom(V/\m V,\m V/\m^2V)$ has rank one. By \eqref{eq:Z2} the image in $\Hom(Z,Z)$ has rank one too. So each of the two maps has a line as its kernel in $\langle p,q\rangle$. We call the algebra \emph{aligned} if these lines are equal and \emph{transverse} if not.

\begin{proposition}\label{prop:transverse}
The algebra $\g$ is aligned.
\end{proposition}

Suppose $\g$ is transverse. We choose the generators such that $y$ kills $Z$ and $x$ kills $V/\m^2V$. So $q$ is a single Jordan block on $V$ and $qZ=0$, $pZ\ne0$. As $p$ and $q$ commute on $V$, we have $p=\sum_{j\ge2}f_jq^j$ on $V$.

Let $\mathfrak a\subseteq K$ be a maximal abelian ideal of $\g$ that contains $M$. As in Section~\ref{sec:twodir}, $C_K(\mathfrak a)=\mathfrak a$. An element outside $K$ that centralizes $\mathfrak a$ could be taken as a generator. Then $[p,q]$ would kill $M$, so $w$ and $K$ would centralize $M$, and $M\subseteq Z$. This is excluded. So $C_\g(\mathfrak a)=\mathfrak a$, and as in \eqref{eq:H1a},
\[
 \dim H^1(\mathfrak h,\mathfrak a)\le2,\qquad \mathfrak h=\g/\mathfrak a .
\]
Let $s=\dim K/\mathfrak a$. Then $s\ge1$ and $\dim\mathfrak a=n-2-s\le12-s$. Since $\mathfrak a/M$ is $q^sV$, a basis of $\mathfrak h$ is $y,x,v_0,\dots,v_{s-1}$ with
\[
 [x,y]=v_0,\quad[y,v_i]=v_{i+1},\quad[x,v_i]=\sum_{j\ge2}f_jv_{i+j},\quad[v_i,v_j]=0,\qquad v_i=0\text{ for }i\ge s .
\]

Let $N=\mathfrak a^*$, and write $X_i$ for the action of $v_i$ on $N$. As before $N/\sum X_iN$ is dual to $Z$ and $N$ is generated by an element $d$. The elements $d,xd$ form a basis modulo $\sum X_iN$, which contains $yd$ and $x^2d$.

\subsection*{Two tests}
Give $y,x,v_i$ the weights $1,\ k,\ k+1+i$, where $k=1$ or $k=2$. Filter $\mathfrak h$ by weight and $N$ by the weight of words applied to $d$. Brackets and actions do not lower weights. So we can use the complexes $C_{\le D}$ and the statements (1) and (2) of Section~\ref{sec:twodir}, with the associated graded objects $\mathcal H,\mathcal N$. In (1) we now use $\mathcal N_i=y\mathcal N_{i-1}+x\mathcal N_{i-k}$ for $i>0$. We get two tests.

\emph{Low test.} The right side of \eqref{eq:H1count} is at most $2$ for every $D$. Here $c^1_D$ depends only on $\mathcal N_j$ with $j<D$, and $\rho_D$ only on the $\mathcal N_j$ with $j\le D-2k-2$ and on the action of $\mathcal H$ on them.

\emph{High test.} Let $\mathcal N_h$ be the last nonzero piece. Then $H^2(\mathcal H,\mathcal N^*)_j\ne0$ for some $j\ge h+\min(s+k+1,2k+3)$. Suppose not. By (2) there is a section $\sigma$ whose cocycle $\omega$ vanishes on inputs of these weights. A nonzero $\tilde m\in N_{\ge h}$ is killed by $\mathfrak h$, so it is a linear form on $\mathfrak a$ that kills $[\g,\mathfrak a]$. It also kills all $[\sigma v_i,\sigma v_j]$, since $v_0,v_1$ have total weight $2k+3$. So it kills $[K,K]=M$.
If $\mathfrak a=M$ this is a contradiction. If not, $\tilde m$ is a nonzero form on $q^sV$ that kills $q^{s+1}V$. So it is not zero on $q^sw$. But modulo $[\g,\mathfrak a]$ the element $q^sw$ is $[\sigma y,\sigma v_{s-1}]=\omega(y,v_{s-1})$, and the weight of $y,v_{s-1},\tilde m$ is at least $h+s+k+1$. So $\tilde m$ kills it, a contradiction.

We also note that $s=1$ implies $\dim\mathfrak a\ne3$. Indeed $\dim\mathfrak a=\dim M+\dim V-s$, where $\dim V\ge2$ because $K$ is not abelian, and $\dim M\ge3$ because $\dim Z=2$ and $M\not\subseteq Z$; here $Z\subseteq M$ by Proposition~\ref{prop:red}. So $\dim\mathfrak a\ge4$ if $s=1$.

\subsection*{Nonzero leading coefficient}
Choose $n_i\in N$ with $x^2d=\sum X_in_i$, and let $a_0$ be the coefficient of $d$ in $n_0$ modulo $\mathfrak hN$. Any choice will do. Suppose first that $a_0\ne0$. We scale $y$ such that $a_0=1$ and take $k=1$. Then in $\mathcal N$ we have $yd=0$ and $x^2d=X_0d$, and $x$ commutes with all $X_i$. By induction
\[
 yx^jd=-jx^{j+1}d,\qquad X_ix^jd=(-1)^i(i+1)!\,x^{i+j+2}d .
\]
Since $X_s=0$, $x^{s+2}d=0$. So $\mathcal N$ is spanned by $x^jd$, $0\le j\le s+1$. But $v_{s-1}$ has weight $s+1$ and does not act as zero on $N$. So all these vectors are nonzero, $\dim\mathfrak a=s+2$ and $n=2s+4$. Hence $s\le5$, and $s\ne1$ by the remark above. The high test needs a nonzero class in weight at least $s+1+\min(s+2,5)$, that is, at least $7,9,10,11$ for $s=2,3,4,5$.
The computation shows that $H^2(\mathcal H,\mathcal N^*)$ is zero in these weights.

\subsection*{Zero leading coefficient}
Now let $a_0=0$ and $k=2$. In $\mathcal N$ we have $yd=0$, so $\mathcal N_1=0$, and $x^2d\in\C X_1d$, because $X_0N_{\ge1}$ has weight at least five. Put
\[
 e=xd,\qquad t_i=X_id,\qquad x^2d=\kappa t_1,\qquad a=f_2,\qquad b=-\tfrac12(a+\kappa),
\]
with $a=0$ if $s\le2$ and $\kappa=0$ if $s=1$. In $\mathcal H$ we have $[x,v_i]=av_{i+2}$. We get $ye=-t_0$ and $yt_i=t_{i+1}$. Also $X_0e=x(ye)-y(xe)=-(at_2+X_0e)-\kappa t_2$, so $X_0e=bt_2$. Commuting with $y$ gives by induction
\[
 X_ie=bt_{i+2}+\sum_{j=0}^{i-1}\binom ijX_jX_{i-1-j}d,\qquad xt_i=at_{i+2}+X_ie .
\]
Put $S=X_0^2d$, $T=X_0X_1d$, $U=X_0X_2d$. Since $\mathcal N$ is generated by $d$ under $x$ and $y$, the pieces of weight $0,2,3,4,5,6$ are spanned by
\[
 d;\quad e;\quad t_0;\quad t_1;\quad t_2;\quad t_3,S ,
\]
respectively. If $s=1$, then $t_1=0$ and $xt_0=0$. So $\dim\mathfrak a\le3$, which is excluded. Let $s\ge2$. The low test gives the following, where each time the missing dimension would make the right side of \eqref{eq:H1count} at least three.
\begin{center}
\begin{tabular}{ccl}
$D$ & $s$ & consequence\\ \hline
$4$ & $\ge2$ & $t_1\ne0$\\
$5$ & $\ge3$ & $t_2\ne0$\\
$6$ & $2,3$ & $\dim\mathcal N_6\ge1$, so $S\ne0$\\
$6$ & $\ge4$ & $\dim\mathcal N_6=2$
\end{tabular}
\end{center}
In these counts the only triple with a test vector that matters has weight six: it is $y,x,v_0$ with $d$, and it gives $\rho_6=1$.

\emph{Case $s=2$.} Here $t_2=t_3=0$, and $0=X_2e=3T$. So $yS=2T=0$ and $xS=(2a+b)U=0$. The weights of $\mathcal N$ are $0,2,3,4,6$. The high test needs a class in weight at least $11$.

\emph{Case $s=3$.} We have $xt_2=X_2e=3T$ and $yS=2T$. So $\mathcal N_7=\C T$. Also $0=X_3e=4U+3X_1^2d$. Put $R=yT=X_1^2d+U=-\frac13U$. Then $xS=(2a+b)U=-3(2a+b)R$, and $\mathcal N_8=\C R$. Next $0=X_4e=10X_1X_2d$. So $yR=0$, $xT=X_1xt_0=(a+b)X_1X_2d=0$, and $\mathcal N_9=0$. Finally $X_2^2d=yX_1X_2d=0$ and $xU=aX_2^2d+X_0X_2e$ with $X_0X_2e=X_2(bt_2)=0$. So $xR=0$, and
$\mathcal N_j=0$ for $j\ge9$. The last weight is $h=6$, $7$ or $8$, and all weights from $2$ to $h$ have dimension one. The high test needs a class in weight at least $h+6$.

\emph{Case $s\ge4$.} Now $\mathcal N$ contains seven vectors of weight at most six, so $12-s\ge7$ and $s\le5$. If $s=5$, then $\dim\mathcal N=7$. The low test with $D=7$ and $\mathcal N_7=0$ gives three classes, a contradiction. If $s=4$ and $\dim\mathcal N=7$, the low test with $D=8$ gives three classes as well. So $s=4$ and $\dim\mathcal N=8$. Since $xt_2=3T$, $yt_3=0$ and $yS=2T$, $\mathcal N_7=\C T$.
If $T=0$, then $X_1^2d+U=yT=0$, so $xt_3=X_3e=4U+3X_1^2d=U$ and $xS=(2a+b)U$. So $\mathcal N_8=\C U$, and the eighth vector is $T$ or $U$. The high test needs a class in weight at least $14$ or $15$, respectively.

If $T\ne0$ (and $s$ is $3$ or $4$), we compare $xX_0e=3bT$ with $aX_2e+X_0xe=(3a+\kappa)T$. This gives $2a=5b$.

So the modules are the following, all with $\kappa=-a-2b$:
\begin{center}
\begin{tabular}{cccc}
$s$ & weights of $\mathcal N$ & parameters & class needed in weight\\ \hline
$2$ & $0,2,3,4,6$ & $a=0$, $b$ & $\ge11$\\
$3$ & $0,2,3,4,5,6$ & $a,b$ & $\ge12$\\
$3$ & $0,2,3,4,5,6,7$ & $2a=5b$ & $\ge13$\\
$3$ & $0,2,3,4,5,6,7,8$ & $2a=5b$ & $\ge14$\\
$4$ & $0,2,3,4,5,6,6,7$ & $2a=5b$ & $\ge14$\\
$4$ & $0,2,3,4,5,6,6,8$ & $a,b$ & $\ge15$
\end{tabular}
\end{center}
The computation shows that in each row $H^2(\mathcal H,\mathcal N^*)$ is zero in the weights needed, for all values of the parameters. This contradicts the high test and proves Proposition~\ref{prop:transverse}.\qed

\section{One direction: the aligned case}\label{sec:aligned}

Let $n\le14$ and $e(\g)=1$. By Proposition~\ref{prop:transverse} $\g$ is aligned. We choose the generators such that $y$ kills $V/\m^2V$ and $Z$. Then $pZ\ne0$, $p$ is a single Jordan block on $V$, and $q=f(p)$ on $V$ for a polynomial $f=at^2+\cdots$ without terms of degree less than two. Put
\[
 u=\dim V,\qquad k=\dim M-2,\qquad n=u+k+4 .
\]
Since $Z\subsetneq M$ we have $k\ge1$.

\subsection*{The graded module}
Here we work with $\mathfrak h=\g/M$ itself. It has the basis $x,y,v_i=p^iw$ for $0\le i<u$. Give these elements the weights $1,2,i+3$. Let $N=M^*$. Since $M^K=Z$ and $Z\subseteq M$, $N$ is generated by an element $d$ such that $d,xd$ is a basis of $N$ modulo $VN$, and $yd,x^2d\in VN$. Filter $N$ by the weight of words applied to $d$, and let $\mathcal H$ and $\mathcal N$ be the graded objects. We use the complexes $C_{\le D}$ and (2) of Section~\ref{sec:twodir} again.
In $\mathcal H$ we have $[x,y]=v_0$, $[x,v_i]=v_{i+1}$, $[y,v_i]=av_{i+2}$, where $v_i=0$ for $i\ge u$. We can scale $y$ such that $a\in\{0,1\}$.

Every element of $VN$ has weight at least three. So $yd=x^2d=0$ in $\mathcal N$. Put $e=xd$ and $t_i=v_id$. Then
\begin{equation}\label{eq:almod}
 ye=-t_0,\qquad v_ie=-\frac{t_{i+1}}{i+2},\qquad xt_i=\frac{i+1}{i+2}\,t_{i+1},\qquad yt_i=at_{i+2}.
\end{equation}
The second equation for $i=0$ follows from $0=[x^2,y]d=xt_0+v_0e=t_1+2v_0e$. The general case follows by commuting with $x$, since $xe=0$ and $xt_i=t_{i+1}+v_ie$. So $\mathcal N$ has the basis $d,e,t_0,\dots,t_{k-1}$ in the weights $0,1,3,\dots,k+2$, and $k\le u$. In particular \eqref{eq:almod} determines $\mathcal N$.

\begin{lemma}\label{lem:top14}
There is a $j\ge k+9$ with $H^2(\mathcal H,\mathcal N^*)_j\ne0$.
\end{lemma}
\begin{proof}
If not, there is a section $\sigma$ with a cocycle $\omega$ that vanishes on inputs of weight at least $k+9$. A nonzero $\tilde m\in N_{\ge k+2}$ is killed by $\mathfrak h$, so as a form on $M$ it kills $[\g,M]$. It also kills $\omega(v_i,v_j)$ for $i\ne j$, since $v_i,v_j$ have total weight at least seven. So it kills $[K,K]=M$, a contradiction.
\end{proof}

\subsection*{Short modules}
The next lemma is essential. For some pairs $(k,u)$ with $u>3k$ the cohomology that we use below is not zero.
\begin{lemma}\label{lem:short}
If $k\le2$, then $u\le3k$.
\end{lemma}
\begin{proof}
Let $W=Z_2(K)/Z$. Since $Z_2(K)$ centralizes $M$, $W$ embeds in $\Hom(V,Z)$. We write the map of an element $s$ as $\alpha\otimes z_0+\beta\otimes z_1$ with $\alpha,\beta\in V^*$. Then $ps$ has the forms $(-\alpha p,\ \alpha-\beta p)$. We give the coordinate $\alpha(v_i)$ the index $i+1$ and $\beta(v_i)$ the index $i$. So $p$ lowers the index by one, and $q$ lowers it by at least two.

\emph{Claim: if $(\alpha,\beta)\in W$ has highest index $j\ge1$, then $\beta(v_j)=(j+1)\alpha(v_{j-1})$.} First let $j=1$, $A=\alpha(v_0)$ and $B=\beta(v_1)$. Then $qs\in Z$, and $ps$ has the forms $(0,(A-B)v_0^*)$. So $p^2s$ and $qps$ are in $Z$. We apply $[p,q]=\ad w$ to $ps$ and get $pqps=-(A-B)z_1$. We apply it to $s$ and compare the coefficients of $z_0$. This gives $qps\equiv Az_0$ modulo $z_1$. So $A=-(A-B)$ and $B=2A$.
If $j>1$, then $p^{j-1}s$ has the top coordinates $(-1)^{j-1}\alpha(v_{j-1})$ and $(-1)^{j-1}(\beta(v_j)-(j-1)\alpha(v_{j-1}))$ of index one, and the case $j=1$ gives the claim.

So the elements of $W$ with highest index $j$ have a leading part that is unique up to scalars, $\alpha(v_{j-1})\neq0$ and $j\le u-1$, and $p$ maps it to a nonzero leading part of index $j-1$. Let $l=\dim W$. Then the indices $0,\dots,l-1$ occur, $p$ acts on $W$ as one Jordan block, and $(\alpha,\beta)\mapsto\beta$ is an isomorphism $W\to(V/p^lV)^*$. Moreover $\alpha=\beta D$ for an operator $D$ of $V/p^lV$ with $Dv_i=\frac1{i+2}v_{i+1}+\cdots$. So $D$ is a single Jordan block.

Let $R$ be the image of $Z_2(K)$ in $V$. Then $R\subseteq p^lV$: for $\beta,\beta'\in(V/p^lV)^*$ let $r(\beta')\in V/p^lV$ be the image of the corresponding element, and $\omega(\beta,\beta')=\beta(r(\beta'))$. The bracket of $Z_2(K)$ is alternating. So $\omega$ and $\omega(D^{\top}\beta,\beta')=\beta(Dr(\beta'))$ are alternating. Hence $D^\top$ is self-adjoint for $\omega$. If $\gamma$ is a cyclic vector for $D^\top$, then
$\omega(D^{\top i}\gamma,D^{\top j}\gamma)=\omega(\gamma,D^{\top(i+j)}\gamma)=\omega(D^{\top(i+j)}\gamma,\gamma)$ is zero. So $\omega=0$ and $r=0$.

Now let $k\le2$. The weight of $v_iv_jd$ is at least six, which is more than $k+2$. So $V^2N=0$ and $M\subseteq Z_2(K)$. Hence $\dim R=l-k$, and $R\subseteq p^lV$ gives $2l\le u+k$. The subspace $M/Z$ of $W$ is stable under $p$. So it consists of the elements with indices less than $k$, and the centralizer of $M$ in $V$ is $E=p^kV$. For $\epsilon\in E$ the form
\[
 (v,t)\longmapsto[[\epsilon,v],t]\in Z
\]
on $V$ is well defined, because $\epsilon$ centralizes $M$, $M$ is abelian and $[M,K]\subseteq Z$. It is symmetric by the Jacobi identity. Let $G$ be its $z_1$-coordinate. Since $[\epsilon,v]\in M$, $G$ is a form on $V/p^kV$, and the $z_0$-coordinate is $G(v,Dt)$. Both are symmetric, so $G(v,Dt)=G(Dv,t)$. Such a $G$ is determined by the $k$ values $G(\gamma,D^i\gamma)$, where $\gamma$ is a cyclic vector of $D$ on $V/p^kV$. If $G=0$,
then $[\epsilon,K]\subseteq Z$ and $\epsilon\in R$. So $u-l=\dim E/R\le k$. With $2l\le u+k$ this gives $2(u-k)\le u+k$.
\end{proof}

\subsection*{The only graded algebras}
Since $n\le14$, we have $u+k\le10$ and $1\le k\le u$. With Lemma~\ref{lem:short} the pairs $(k,u)$ are
\[
\begin{array}{c|ccccc}
k&1&2&3&4&5\\ \hline
u&1,2,3&2,\dots,6&3,\dots,7&4,5,6&5
\end{array}
\]
For each pair and for $a=0$ and $a=1$ we have one pair $(\mathcal H,\mathcal N)$. The computation shows that $H^2(\mathcal H,\mathcal N^*)_j=0$ for all $j\ge k+9$ if $k\le4$. For $k=u=5$ the sum of these spaces is one-dimensional and lies in weight $14$. So Lemma~\ref{lem:top14} gives $k=u=5$. In particular $n=14$.

This proves the first statement of Theorem~\ref{thm:least}.

\section{Dimension fourteen}\label{sec:complete}

Let $n=14$ and $e(\g)=1$. We continue with $k=u=5$. By (2) there is a section $\sigma$ with a cocycle $\omega\in C_{\le14}$. Let $F_s\subseteq\g$ be the sum of the span of the $\sigma(h)$ for the basis elements $h$ of $\mathfrak h$ of weight at least $s$ and of the annihilator of $N_{\ge15-s}$ in $M=N^*$. Since $\omega\in C_{\le14}$ and $\mathfrak h_{\ge i}N_{\ge j}\subseteq N_{\ge i+j}$, we have $[F_i,F_j]\subseteq F_{i+j}$. The associated graded algebra $\mathcal G$ is the extension of $\mathcal H$ by $\mathcal N^*$, where the dual of a vector of weight $r$ has the weight $14-r$. Its
cocycle is the component $\omega_{14}$ of $\omega$ of weight $14$. The class of $\omega_{14}$ is not zero. If it were, we could change $\sigma$ such that $\omega\in C_{\le13}$, and the proof of Lemma~\ref{lem:top14} would give a contradiction. As $H^2(\mathcal H,\mathcal N^*)_{14}$ is a line, $\mathcal G$ is determined by $a\in\{0,1\}$ up to graded isomorphism: a coboundary is a homogeneous change of section, and a factor is a scaling of $\mathcal N^*$. We denote it by $\mathcal G(a)$. The weights of $\mathcal G$ are $1,\dots,7$ and $7,8,9,10,11,13,14$.

For a graded algebra $\mathcal G$ let $H^i(\mathcal G,\mathcal G)_r$ be the part of degree $r$ of the cohomology of the adjoint module. We will use the following principle. \emph{Let $\mu$ be a bracket with $\mu(F_i,F_j)\subseteq F_{i+j}$ and graded algebra $\mathcal G$, let $D_0$ be a derivation of $\mathcal G$ of degree $r\ge0$, and let $H^2(\mathcal G,\mathcal G)_j=0$ for all $j>r$. Then $\mu$ has a derivation with the leading part $D_0$.}
Indeed, we identify the spaces of $\mu$ and $\mathcal G$ by a homogeneous basis. Then $\delta_\mu D_0$ has components of degree greater than $r$ only. Suppose $D$ has the leading part $D_0$ and the lowest component of $\delta_\mu D$ has degree $j>r$. This component is a $2$-cocycle of $\mathcal G$, since $\delta_\mu D$ is a cocycle of $\mu$. So it is $\delta_{\mathcal G}h$ for a map $h$ of degree $j$, and we replace $D$ by $D-h$. After finitely many steps $\delta_\mu D=0$.

\subsection*{The case $a=0$ does not occur}
For $\mathcal G=\mathcal G(0)$ the computation gives the following dimensions of the spaces of derivations of degree $r$ and of $H^2(\mathcal G,\mathcal G)_r$:
\[
\begin{array}{c|ccccccccccccc}
r&1&2&3&4&5&6&7&8&9&10&11&12&13\\ \hline
\Der&1&1&1&1&1&2&2&1&1&1&1&2&1\\
H^2&0&2&1&1&1&1&0&0&0&0&0&0&0
\end{array}
\]
The derivations of degree $r\le5$ are the multiples of $\ad(v)$, where $v$ spans the part of weight $r$. So they are leading parts of inner derivations of $\g$. By the principle the derivations of degree $r\ge6$ are leading parts of derivations of $\g$ as well. So $\g$ has $16$ derivations with linearly independent leading parts, and $e(\g)\ge2$. This is a contradiction.

\subsection*{The case $a=1$}
\begin{lemma}\label{lem:G1}
$\mathcal G(1)$ is isomorphic to $B$ as a graded algebra.
\end{lemma}
\begin{proof}
We read off from Table~\ref{tab} with $p=0$ that $K=[B,B]$ is spanned by all basis vectors except $e_1,e_2$, and that $M=[K,K]$ has the basis $e_7+3f_7,f_8,f_9,f_{10},f_{11},f_{13},f_{14}$. It is abelian, because two of its basis vectors have total weight at least $15$. Let $x=e_1$, $y=e_2$, $w=[x,y]=e_3$. Then $pw,p^2w,p^3w,p^4w$ are $2e_4,6e_5,24e_6,120e_7$. These five vectors form a basis of $V=K/M$, and $p^5w=0$. Also $qw=[e_2,e_3]=e_5=\frac16p^2w$. Since $w$ generates $V$ under $p$, $q=\frac16p^2$ on $V$. The quotient $B/M$ is the
algebra $\mathcal H$ with $u=5$ and $a=\frac16$. The module $N=M^*$, where the dual of a vector of weight $s$ gets the weight $14-s$, has the weights $0,1,3,4,5,6,7$. It is generated by its vector $d$ of weight zero, since $Z(B)=\C f_{14}$. We have $yd=x^2d=0$, because weight two does not occur. So $N$ is the module $\mathcal N$ with $k=5$. The cocycle of the extension has weight $14$. Its class is not zero, because otherwise the proof of Lemma~\ref{lem:top14} would show that the form $\tilde m$ of weight seven kills $[K,K]=M$. After scaling $y$ we obtain $\mathcal G(1)$.
\end{proof}

\begin{proposition}\label{prop:complete}
Let $n=14$ and $e(\g)=1$. Then $\g\cong\mu_p$ for some $p\in\C^5\setminus\{0\}$.
\end{proposition}
\begin{proof}
By the above, $\g$ is given by a bracket $\mu=\sum_{r\ge0}\mu^{(r)}$ on the graded space with the basis $e_1,\dots,f_{14}$ of Section~\ref{sec:family}, where $\mu^{(r)}$ has degree $r$ and $\mu^{(0)}=B$. The computation gives
\[
 \dim H^2(B,B)_r=2,1,1,1\quad\text{for }r=2,3,4,5,\qquad H^2(B,B)_r=0\quad\text{for the other }r\ge1 .
\]
For $2\le r\le5$ the maps $L_r(p)$ of \eqref{eq:linear} are cocycles, because the Jacobi identity holds for $\mu_p$ for all $p$: put the parameters of weight less than $r$ equal to zero and take the part that is linear in those of weight $r$. By Lemma~\ref{lem:B}(2) their classes form a space whose dimension is the number of parameters of weight $r$. So every class in $H^2(B,B)_r$, $r\ge1$, contains exactly one $L_r(p)$, where $L_1=0$ and $L_r=0$ for $r>5$.

Suppose that $\mu^{(i)}=\mu_p^{(i)}$ for all $i<r$, where $r\ge1$ and the parameters of $p$ of weight at least $r$ are zero. In degree $r$ the Jacobi identity expresses $\delta_B\mu^{(r)}$ by the $\mu^{(i)}$ with $0<i<r$. So $\mu^{(r)}-\mu_p^{(r)}$ is a cocycle, and it is $L_r(p')+\delta_Bh$ for some $p'$ with entries of weight $r$ only and some $h$ of degree $r$. By \eqref{eq:linear}, $\mu_{p+p'}$ and $\mu_p$ agree in degrees less than $r$ and differ by $L_r(p')$ in degree $r$. The
base change $1+h$ or $1-h$ of $\mu$ does not change the degrees less than $r$ and removes $\delta_Bh$. So after this change $\mu$ and $\mu_{p+p'}$ agree in all degrees up to $r$. We repeat this for $r=1,\dots,13$. So $\g\cong\mu_p$ for some $p$. Since $e(B)=2$ by Lemma~\ref{lem:B}(1), $p\ne0$.
\end{proof}

This completes the proof of Theorem~\ref{thm:least}.

\section{The computations}\label{sec:comp}

The programs are in the folder named at the end of this paper. All of them compute exactly, with rational numbers and polynomials in the parameters.

\subsection*{The family}
The program \texttt{verify.py} reads the file from which Table~\ref{tab} is typeset, so that the
printed table is the one that is checked. It verifies the following.
\begin{enumerate}
\item[(a)] Every coefficient in the table is homogeneous of the weight stated in Proposition~\ref{prop:jacobi}.
\item[(b)] The Jacobi identity holds for all triples of basis vectors, as an identity of polynomials in the five parameters.
\item[(c)] The linear map $\delta_B$ on the $196$-dimensional space of linear maps $V\to V$ has rank $180$. The
 sixteen maps in Lemma~\ref{lem:B}(1) are derivations of $B$ and are linearly independent.
\item[(d)] For $r=2,3,4,5$ the restriction of $\delta_B$ to the maps of degree $r$ has rank $11,11,10,8$. Adding the coefficients
 of $p_2,q_2$, of $p_3$, of $p_4$ and of $p_5$ in $L_r(p)$ as further columns raises the
 rank to $13,12,11,9$.
\item[(e)] The brackets displayed in Theorem~\ref{thm:example} are those of the table for $p=(0,0,0,1,0)$. For this bracket $\mu$ the
 map $\delta_\mu$ has rank $181$, so $\dim\Der\mu=196-181=15$.
\end{enumerate}
Since $\dim\Der B=196-\operatorname{rank}\delta_B$, (c) is Lemma~\ref{lem:B}(1). In (d) the rank increases by the number
of parameters of weight $r$. So no nontrivial combination of the added columns is in the image of $\delta_B$, which is Lemma~\ref{lem:B}(2).
No rank of a matrix depending on parameters is needed: for general $p$ the passage
from $B$ to $\mu_p$ is made in the proofs above. In particular there are no exceptional values of $p$ to exclude.

\subsection*{Cohomology in the case analysis}
In Sections~\ref{sec:twodir}--\ref{sec:aligned} we have a graded Lie algebra $\mathcal H$ and a graded module $\mathcal N$, given by the action of two generators of $\mathcal H$ on a basis. The programs compute the action of the other
basis vectors by commutation and check the Jacobi identity and all module identities. They then write down the differentials $\partial^1,\partial^2$ on $C^1(\mathcal H,\mathcal N^*)_j$ and $C^2(\mathcal H,\mathcal N^*)_j$ and check that $\partial^2\partial^1=0$.
If $r_1$ and $r_2$ are lower bounds for the ranks and $r_1+r_2=\dim C^2_j$, then $H^2(\mathcal H,\mathcal N^*)_j=0$. \emph{All ranks are bounded from below for every value of the parameters}, either by minors that have no common zero among the parameter values in question or by elimination with rational pivots only.

\emph{Two directions} (\texttt{modules.py}). (A) In the weights $2,3,4$ the ranks of $\partial^1$ are $1,3,6$ and those of $\partial^2$ are $0,0,1$. The program finds the minors $-1,-2,-\frac32$ and, in weight $4$, $-1$. In weight $1$ there are no $2$-cochains. For the other statements $\partial^2$ is injective, or $\partial^1$ has the stated rank, because of the following minors of size $c=\dim C^2_j$ or as given.
\begin{center}
\begin{tabular}{lll}
statement & weight (size) & minors\\ \hline
(B), $s=3$ & $9\,(4),\ 10\,(1)$ & $1;\ -1$\\
(B), $s=4$, $a\ne0$ & $9\,(14),\ 10\,(8),\ 11\,(4)$ & $\frac89a^5;\ a^2;\ a^2$\\
(C), $\partial^1$ & $5\,(9)$ for $a\ne0$; $5\,(8)$ for $a=0$ & $4a;\ 3$\\
(D) & $10\,(12),\ 11\,(6),\ 12\,(2)$ & $\frac92b^4$ and $-\frac12c^2;\ 1;\ 1$
\end{tabular}
\end{center}
In larger weights there are no $2$-cochains.

\emph{The transverse case} (\texttt{transverse.py}). The program builds the four modules with $x^2d=X_0d$ and the six modules in the table of Section~\ref{sec:transverse}. It checks that $H^2(\mathcal H,\mathcal N^*)_j=0$ from the stated weight up to the last weight with a $2$-cochain. It also evaluates the right side of \eqref{eq:H1count} for the low tests.

\emph{The aligned case} (\texttt{aligned.py}). For each of the $17$ pairs $(k,u)$ and each $a\in\{0,1\}$ the program builds the module \eqref{eq:almod} and computes $\dim H^2(\mathcal H,\mathcal N^*)_j$ for all $j\ge k+9$. Here there are no parameters.

\subsection*{Cohomology of the two graded algebras}
The program \texttt{aligned.py} also constructs $\mathcal G(0)$ from a cocycle of weight $14$ that is not a coboundary, and reads $B$ from Table~\ref{tab}. For both it computes the dimensions of the derivations and of $H^2(\mathcal G,\mathcal G)$ in all positive degrees. These are the numbers in Section~\ref{sec:complete}.

\section{Questions}

\begin{question}
For which $n$ is there a nilpotent Lie algebra of dimension $n$ with exactly $n+1$ independent derivations? Are there infinitely many such $n$?
\end{question}
We know only the answer for $n\le14$: among these only $n=14$ occurs, over a field of characteristic zero.

\begin{question}
How do these statements change in positive characteristic? Theorem~\textup{\ref{thm:bound}} holds there, but the proof of Theorem~\textup{\ref{thm:family}} uses characteristic zero.
\end{question}

\section*{Availability and use of AI}
\emph{Availability.} The programs and the table are in the folder \path{papers/derivations/ancillary} of the author's own public repository
\begin{center}
\url{https://github.com/paglijoh-code/gap-algebras-three-forms}.
\end{center}
The command \texttt{sh run.sh} runs all checks in about a minute. It needs Python 3.8 or newer and the package SymPy. The program \texttt{verify.py} needs no package.

\emph{Use of AI.} The results were discovered with AI research tools directed by the author. The text of this paper was written
mainly by AI tools. AI systems also searched the literature and checked the proofs, and the changes they asked for were made.

\emph{The case analysis.} The proof of Theorem~\ref{thm:least} in Sections~\ref{sec:red}--\ref{sec:complete} is long. Two AI referees that had not written it each went through every step, recomputed the ranks with separate programs, and found no gap and no missing case. The programs were also written by AI systems. The proof has not been checked line by line by a person.
The lower bound, the example and the family in Sections~\ref{sec:bound}--\ref{sec:iso} do not depend on it.

\emph{Reading.} The author has read the abstract and the introduction, and relies on the exact computations and on checks by AI systems for the rest. There has been no peer review by a journal.

\emph{Formal proof.} The results of this paper have not been formalized.

\end{document}